\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,top=1.05in,bottom=1.04in,left=1.10in,right=1.10in,
 headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\expandafter\def\csname SourceSansPro@scale\endcsname{.93}

\usepackage{microtype,fancyhdr,xcolor}
\usepackage[hypertexnames=false,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{172F43}
\definecolor{teal}{HTML}{00645E}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={A Penrose inequality on a single null hypersurface},
 pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{theoremA}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\bn}{\mathbf n}
\newcommand{\bD}{\mathbf D}
\newcommand{\bP}{\mathcal P}
\newcommand{\En}{\mathcal E}

\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sky}{\dd\omega}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\mT}{\mathsf T}
\newcommand{\mJ}{\mathcal J}

\newcommand{\mG}{\mathcal G}
\newcommand{\mQ}{\mathscr Q}
\newcommand{\mA}{\mathscr A}
\newcommand{\mC}{\mathcal C}
\newcommand{\mF}{\mathcal F}
\newcommand{\mR}{\mathcal R}
\newcommand{\Id}{\mathrm{Id}}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\rad}{a_\circ}
\newcommand{\T}{\mathcal T}
\newcommand{\Cm}{\mathbb C}
\newcommand{\tR}{R_1}
\newcommand{\cw}{\mathsf w}
\newcommand{\bbs}{b\otimes b^\sharp}
\newcommand{\Lb}{\Lambda_b}
\newcommand{\mK}{\mathcal K}
\newcommand{\cX}{\mathcal X}
\newcommand{\Dc}{\mathscr D}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\small\sffamily\bfseries\color{teal}PREPRINT \quad / \quad DECEMBER 2026\par}
\vspace{15pt}
{\LARGE\bfseries\color{ink}A Penrose inequality on \\[4pt] a single null hypersurface\par}
\end{center}
\vspace{14pt}
\begin{abstract}
We bound the area of a sphere with one nonnegative transverse null expansion by observations on a later sphere of an expanding null hypersurface. The energy and momentum of the later sphere are computed from its metric, expansions and normal connection. In four spacetime dimensions with cosmological constant $-3\nu\le0$ their invariant mass is at least $(\rad+\nu\rad^3)/2$, where the first sphere has area $4\pi\rad^2$. The proof uses the three null constraints and a dominant energy condition along the generators. The intervening shear can be arbitrary as long as the sheet stays regular and expanding. At an asymptotically flat end we bound four limiting translation moments. In a normalized Bondi--Sachs chart these give the Bondi mass inequality. We identify the constrained fields at equality under smooth end assumptions. At a constant anti-de Sitter boundary time we obtain the Schwarzschild--anti-de Sitter bound for all initial areas. For a source-free Maxwell field the optimal bound is the minimum Reissner--Nordstr\"om mass with the given cosmological constant and charge among horizon radii at least $\rad$. The argument allows radiation in both polarizations. At finite distance, knowing any fixed number of low angular harmonics of the normal electric field can leave the entire improvement from charge undetectable. The main estimate is a sum of squares for the two-dimensional linear maps describing the deformation of infinitesimal bundles of rays. The comparison depends on a one-form on the sphere, fitted by solving a divergence and curl problem with two free mean values.
\end{abstract}

\section{What can the second sphere tell us?}

A marginal sphere sends a family of light rays out to infinity. How much mass must an observer there assign to the system? The area of the sphere gives the proposed lower bound. The area of an individual pencil of rays can change quite differently from the total area. One can alter the ratio of the two axes of a pencil, or rotate its axes by successive strains. This makes the relation between an area element at the source and a solid angle at the observer an essential part of the problem.

We first stop the rays at a second sphere. This eliminates any question of what one could put beyond the observing sphere. It also makes it possible to state a sharp inequality if the rays subsequently focus, or if the geometry beyond the observation is unknown. The proof will require keeping track of the two axes of each pencil in a parallel frame. In particular, the rotation left by a succession of shears contributes to the estimate.

\subsection{The finite inequality}

Use signature $(-+++)$ and units $G=c_{\mathrm{light}}=1$. Consider a smooth null cylinder between spacelike spherical sections $S_0,S_1$, each meeting each generator once, at strictly positive separation. Direct a generator $\ell$ from $S_0$ to $S_1$. On each section choose the other null normal $n$ with $\ell\cdot n=-1$. Write $q$ for the metric, $K_q$ for its Gauss curvature, and $\theta,p$ for the expansions along $\ell,n$. Assume
\[
 \theta>0 \quad\hbox{on the cylinder}, \qquad
 p\ge0 \quad\hbox{on } S_0,\qquad |S_0|=4\pi\rad^2 .
\]
For a past-directed sheet running outwards, $-\ell$ points to the future and inwards, $-n$ to the future and outwards. The assumptions then include a marginally outer trapped first sphere with strictly negative future inward expansion. Time reversal gives the other orientation.

Set $\Lambda=-3\nu$, $\nu\ge0$, and $\T=G_{\rm Ein}+\Lambda g_{\rm spacetime}$. We suppose that $-\T^\sharp(\ell)$ is causal with the orientation of $\ell$, or zero. Only this direction of the dominant energy condition will be used. Define on $S_1$
\begin{equation}\label{eq:flux}
 w(X)=-g_{\rm spacetime}(n,\nabla_X\ell),\qquad
 Z=w-\dd\log\theta,\qquad
 F_\tau=K_q+\tfrac12\theta p+\dv_q Z+\tau|Z|_q^2.
\end{equation}
Rescaling $\ell,n$ by $\phi,\phi^{-1}$ respectively, with $\phi>0$, adds $\dd\log\phi$ to $w$ and preserves $Z$ and $F_\tau$. The choice of the marked null line $\ell$ is part of the observation.

Uniformize $q_1=\tR^2\gamma$, with $\gamma$ unit round and $\bn$ the unit direction vector. Write $\sky=\dd\Omega_\gamma/(4\pi)$ and use brackets for its integral. Put
\begin{equation}\label{eq:mass}
 \bP_\tau=(\En_\tau,\bD_\tau)
 =\tfrac12\av{(1,\bn)\tR^3(F_\tau+\nu)}
 =\frac1{8\pi}\int_{S_1}(1,\bn)\tR(F_\tau+\nu)\,\dd A_q .
\end{equation}
Any two oriented uniformizations are related by a M\"obius transformation. Its Lorentz representative $A$ has $A(1,\bn)=\Phi(1,\widetilde{\bn})$, $\widetilde\gamma=\Phi^{-2}\gamma$. Hence $\widetilde{\tR}=\Phi\tR$ and $\widetilde{\bP}_\tau=A\bP_\tau$. All boosts are allowed, with the same two physical cuts. Suppress $\tau$ at the value $1/3$.

\begin{theorem}\label{thm:finite}
In every uniformization one has
\begin{equation}\label{eq:main}
 \En\ \ge\ \sqrt{|\bD|^2+m_\nu(\rad)^2},\qquad
                 m_\nu(\rad)=\tfrac12(\rad+\nu\rad^3).
\end{equation}
Equality holds precisely for the following constrained data in a rest frame. In the affine parameter $s$ from $S_0$ normalized by $\theta|_{S_1}=2/\tR$ (equivalently $\theta|_{S_0}=2/\rad$ on this equality class), the levels are round, $r=s+\rad$, and
\begin{equation}\label{eq:radial}
 q=r^2\gamma,\qquad \theta=2/r,\qquad w=0,\qquad
 p=-\frac{1-2m_\nu(\rad)/r+\nu r^2}{r},\qquad \T(\ell,\cdot)=0 .
\end{equation}
The last cut may be any later graph. The coefficient $1/3$ is the least one for which \eqref{eq:main} holds at all areas and finite separations, for any fixed $\nu\ge0$.
\end{theorem}

These are the constrained fields on a radial null hypersurface of Schwarzschild or Schwarzschild--anti-de Sitter. The transverse shear does not figure in this rigidity statement. Nor does $\T(\ell,\cdot)=0$ imply that all components of the stress tensor vanish. No spacelike filling, enclosure hypothesis, sign of the last Gauss curvature or sign of the last transverse expansion is needed. Regular expansion between the cuts is a substantial hypothesis.

At null infinity in the asymptotically flat case, the limit of \eqref{eq:mass} gives the Bondi four-momentum. Theorem~\ref{thm:bondi} gives an integral condition for the four limits to exist even when the mass aspect fails to converge. At a smooth end the equality class then includes nonradial Schwarzschild null sheets. In the anti-de Sitter case Theorem~\ref{thm:ads} gives the bound for the energy and conformal dipole at a constant boundary time. For both limits the contribution of the term with coefficient $\tau$ tends to zero. Theorem~\ref{thm:charge} extends the finite, Bondi and anti-de Sitter inequalities to electric and magnetic charge. Proposition~\ref{prop:chresolution} quantifies the loss of information from replacing the measured charge density by its low angular harmonics. Appendix~\ref{app:electro} realizes the sharpness examples in smooth solutions of the Einstein--Maxwell equations.

\subsection{Plan of the proof}

Fix a round sky. The mass inequality follows from an estimate for its energy component. We extend two optical fields past the observation by explicit formulas. The special coefficient $1/3$ pays exactly for this extension. On the resulting half-lines we isolate the part of the energy independent of the cosmological constant. A bound for this part, together with the power mean inequality, suffices at all $\nu$.

The angular momentum constraint relates a first angular derivative of the optical coframe to the normal connection. We pair it with a one-form suggested by light rays in Schwarzschild. Each ray has an impact parameter. We allow these parameters to vary independently over the sky, even when no family of orthogonal connecting surfaces exists for the comparison rays. The new unknowns are the impact one-form $b$ and a common length $a$. All inverse matrices in the argument refer to the actual regular sheet.

The radial problem first gives a difference of two positive quadratic forms and a determinant of indefinite sign. The focusing equation and absence of twist turn the difference into squares. The determinant depends on two radial moments and on $\nabla b$. We prescribe the divergence and curl of $b$ to reduce the dangerous part to two constants. Their removal requires a radial test with a nonzero limit at infinity after rescaling. Its boundary term, averaged over the sky, has the right sign provided one scalar matching equation holds. The proof of solvability uses the delay of the comparison rays near the Schwarzschild photon sphere. The fit is global in the size of the data.

Sections~\ref{sec:obs}--\ref{sec:finish} form a complete, self-contained proof of Theorem~\ref{thm:finite}, the uncharged finite-distance inequality together with the sharpness of its coefficient for auxiliary metrics; the analytic core is Theorem~\ref{thm:abstract} in Section~\ref{sec:coframe}, which is stated for abstract characteristic data. Sections~\ref{sec:bondi}--\ref{sec:ads} (the asymptotically flat Bondi limit and the anti-de Sitter boundary limit), Section~\ref{sec:charge} (the Einstein--Maxwell charge threshold, the restarted extremal cut and the finite-harmonic resolution) and Appendix~\ref{app:electro} (local smooth four-dimensional vacuum and electrovacuum realizations) are extensions of this core, and none of Sections~\ref{sec:obs}--\ref{sec:ads} depends on Section~\ref{sec:charge} or Appendix~\ref{app:electro}. Sections~\ref{sec:bondi} and~\ref{sec:ads} share only the uniformization Lemma~\ref{lem:unif}; the limiting charged statements of Section~\ref{sec:charge} use Sections~\ref{sec:bondi}--\ref{sec:ads}, and only the smooth-realization clause of Proposition~\ref{prop:chresolution} uses Appendix~\ref{app:electro}.

\subsection{Related work}

With the normalizations converted, $F_0$ in \eqref{eq:flux} is Roesch's geometric flux \cite[Definition 1.4]{roesch}. His mass uses the two-thirds power of the flux, and his variation formula \cite[Theorem 1.1]{roesch} identifies a convexity condition for monotonicity. We make no monotonicity assertion about \eqref{eq:mass}. For a marginal sphere in the asymptotically flat problem, Sauter's calculation for a shear-free vacuum exterior \cite[eqs.~(4.81)--(4.85)]{sauter} already gives the energy with coefficient $1/3$ in a chosen sky, before minimizing over skies. Theorem~\ref{thm:finite} compares this type of measurement on a generally nonmarginal sphere to an \emph{earlier} area across a shearing region.

Mars and Soria \cite[Theorem 1]{mars} bound the area by the limiting Hawking energy along a distinguished geodesic foliation. That foliation need not have a round limiting metric. An unrefereed preprint \cite[Theorem 1.1 and Corollary 1.2]{cks} proposes a different route to a Bondi inequality. It starts from a complete spacelike exterior with Cha--Khuri--Sakovich hyperboloidal asymptotics \cite{cha} and a strictly future-timelike initial-data charge, and the area it controls is an enclosing area. Our proof uses only data on the null sheet. In particular, it does not use a spacelike Penrose inequality.

\section{The cost of the observation}\label{sec:obs}

Label the generators by the terminal sky. Take $s=0$ on $S_0$, with affine scale along each ray fixed by $\theta=2/\tR$ at $S_1$. Write
\[
 S_1=\{s=T(x)\},\qquad r^2=\dd A_q/\dd\Omega_\gamma,\qquad
 r_i=r(0,\cdot),\qquad h=q/r^2,\qquad u=\tR-T .
\]
Thus $r(T)=\tR$, $r'(T)=1$, where primes denote $\partial_s$ at fixed label. The function $u$ is the radius one would infer at $s=0$ by continuing the last rate of increase of $r$ backwards. The actual radius can be smaller.

On affine levels $\ell=\partial_s$, set $B=q^{-1}q'/2$, $\theta=\tr B=2r'/r$, $\rho=r'/r$, and $\sigma^2=\tr((B-\rho\Id)^2)/2$. Here $\sigma$ is the operator norm of the shear. Let $2j=\T_{\ell\ell}$, $J_m=\T_{\ell A}\,\dd x^A$, $e=\T_{\ell n}$. The hypotheses give
\begin{align}
 &j,e\ge0,\qquad |J_m|_q^2\le 4je,\label{eq:cone}\\
 &r''/r=-\sigma^2-j,\label{eq:focus}\\
 &w'+\theta w=-\dv_q B+\dd\theta+J_m,\label{eq:mom}\\
 &(r^2p)'=r^2(-K_q+\dv_q w+|w|_q^2+e-3\nu).\label{eq:cross}
\end{align}
The equations use $p,w$ on the constant-$s$ sections, up to their inner traces at the final graph. Throughout, angular differentiation of a field on the cylinder holds $s$ fixed unless a graph is specified.

For the signs, use $\mR(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$ and transported tangents $e_A$ with $[\ell,e_A]=0$. Then $\nabla_A\ell=B^D{}_A e_D+w_A\ell$ and $\nabla_\ell n=w^\sharp$. Taking screen traces gives $\Ric_{\ell\ell}=-\theta'-\tr B^2$ and $\Ric_{\ell A}=w_A'+\theta w_A+(\dv_q B)_A-\partial_A\theta$. In $G_{{\rm Ein},\ell n}=\tfrac12 q^{AB}\Ric_{AB}$ the screen curvature contributes $K_q+\theta p-\tr(BB_n)$ by Gauss, with $qB_n$ the other null second form. The mixed contribution is $p'+\tr(BB_n)-\dv_q w-|w|_q^2$, by differentiating the other second form along $\ell$. This gives \eqref{eq:cross}. The rest of the proof requires just \eqref{eq:cone}--\eqref{eq:cross} and the section change below. In particular it applies to abstract characteristic data satisfying them.

By concavity and the terminal slope,
\begin{equation}\label{eq:tangent}
 r'\ge1,\qquad s+r_i\le r(s,x)\le s+u(x),\qquad
                   \av{r_i^2}=\rad^2.
\end{equation}
To estimate the energy, continue the fields beyond $T(x)$ by
\begin{equation}\label{eq:tail}
 r=s+u,\qquad q=r^2\gamma,\qquad
 w=\frac{\tR^2 Z}{r^2}-\frac{\dd u}{r},\qquad j=e=0,\quad J_m=0 .
\end{equation}
Here $Z$ is computed on $S_1$. The appended fields solve \eqref{eq:focus} and \eqref{eq:mom}. We do not need a spacetime beyond $S_1$ or a choice of $p$ on the appended part.

The continuation \eqref{eq:tail} is forced rather than chosen. Continuing shear-free and matter-free past $S_1$ with $r'(T)=1$ forces $r''=0$ by \eqref{eq:focus}, hence $r=s+u$; with $q=r^2\gamma$ and $B=r^{-1}\Id$ the momentum constraint \eqref{eq:mom} becomes $(r^2w)'=-\dd u$, and requiring the graph connection $w-B^*\dd T$ at $s=T(x)$ to equal the connection $w_g$ of $S_1$ fixes the constant of integration, which gives \eqref{eq:tail} and, through $\int_{\tR}^\infty\rho^{-4}\,\dd\rho=1/(3\tR^3)$, the exact cost $\tfrac13$ in \eqref{eq:terminalcost} below.

A \emph{parallel coframe} on an interval of $s$ is an orientation-preserving ($\det E>0$) field $E$ of linear maps from the tangent planes of the label sphere to those of the round sky with
\begin{equation}\label{eq:parallel}
 q=E^*\gamma E,\qquad E'=EB .
\end{equation}
The two conditions are compatible since $qB=q'/2$ is symmetric. One exists on each interval, by solving the linear equation from the positive square root of $\gamma^{-1}q$ at one level, and two of them differ by left multiplication by an $s$-independent field of rotations. Write $*_q\beta=\iota_{q^{-1}\beta}\dd A_q$ for one-forms $\beta$.

\begin{lemma}\label{lem:eta}
Let $E$ be a parallel coframe, $(\mathfrak e_1,\mathfrak e_2)$ a local oriented $\gamma$-orthonormal frame and $e_i=E^{-1}\mathfrak e_i$. The relative connection form
$\eta=q(\nabla^q e_1,e_2)-\gamma(\nabla^\gamma\mathfrak e_1,\mathfrak e_2)$, at fixed $s$, is a global one-form on the sphere, and
\begin{align}
 K_q\,\dd A_q&=\dd\Omega_\gamma-\dd_x\eta ,\label{eq:gb}\\
 \eta'&=-*_q(\dv_q B-\dd\theta)=*_q(w'+\theta w-J_m) .\label{eq:etaprime}
\end{align}
Consequently $(K_q\,\dd A_q)'=\dd_x{*_q}(\dv_q B-\dd\theta)=-\dd_x{*_q}(w'+\theta w-J_m)$: the linearized Gauss curvature formula, rewritten by the momentum constraint.
\end{lemma}

\begin{proof}
The frame $(e_i)$ is oriented and $q$-orthonormal since $\det E>0$. Rotating $(\mathfrak e_i)$ by an angle $\phi$ rotates $(e_i)$ by the same angle, and both connection forms change by $\dd\phi$, so $\eta$ is invariant and global. Equation \eqref{eq:gb} is the difference of the structure equations $\dd\omega=-K\,\dd A$ for the two metrics. For \eqref{eq:etaprime}, $(E^{-1})'=-BE^{-1}$ gives $e_i'=-Be_i$. Differentiating $q(\nabla^q_X e_1,e_2)$ in $s$, with $q'=2qB$, the terms undifferentiated in $B$ cancel and leave
$(\nabla^q_{e_1}(qB))(X,e_2)-(\nabla^q_{e_2}(qB))(X,e_1)$.
Comparing its values at $X=e_1,e_2$ with those of $\dv_qB-\dd\theta$ identifies it with $-*_q(\dv_qB-\dd\theta)$, and \eqref{eq:mom} gives the second form. Differentiating \eqref{eq:gb} in $s$ and substituting \eqref{eq:etaprime} gives the last assertion.
\end{proof}

\begin{lemma}\label{lem:balance}
With $p_0=p|_{S_0}$ one has
\begin{align}
 2\En&=2\En_*+\nu\av{u^3+3\int_0^T((s+u)^2-r^2)\,\dd s},\label{eq:balance}\\
 2\En_*&=\av{u+r_i^2p_0+\int_0^\infty (|w|_h^2+r^2 e)\,\dd s}.\label{eq:flat}
\end{align}
In particular $2\En\ge 2\En_*+\nu\rad^3$.
\end{lemma}

\begin{proof}
Write $k_T=\dd T$, and use $q_1$ for contractions at the upper endpoint unless otherwise indicated. A subscript $g$ refers to the graph $S_1$. Its tangents are $e_A+(k_T)_A\ell$ and its other null normal is $n+k_T^\sharp+|k_T|^2\ell/2$. Computing the traces along these tangents gives
\[
 w_g=w-B^*k_T,\qquad
 p_g=p+\Delta_{q(s)}T+2w\cdot k_T+\tfrac12\theta|k_T|^2-2(qB)(k_T^\sharp,k_T^\sharp).
\]
Here $B^*$ acts on covectors and $\Delta_{q(s)}$ uses the connection of the affine level at $s=T$.

\emph{Step 1: the graph Laplacian.} In the labels $x$ the graph metric is $q_{ij}(T(x),x)=(q_1)_{ij}$, whose coordinate derivatives are $\partial_l q_{ij}+2(qB)_{ij}(k_T)_l$. Hence, with $k=k_T$ and all fields at $s=T$, the two Levi-Civita connections differ by
\begin{equation}\label{eq:dGamma}
 \delta\Gamma^m_{ij}=q^{mn}\big((qB)_{ni}k_j+(qB)_{nj}k_i-(qB)_{ij}k_n\big).
\end{equation}
Since $q^{ij}\delta\Gamma^m_{ij}k_m=2(qB)(k^\sharp,k^\sharp)-\theta|k|^2$, one has $\Delta_{q_1}T=\Delta_{q(T)}T+\theta|k_T|^2-2(qB)(k_T^\sharp,k_T^\sharp)$, and since $\theta=2/\tR$ along $S_1$,
\begin{equation}\label{eq:graph}
 p_g=p+\Delta_{q_1} T+2w\cdot k_T-\tfrac12\theta|k_T|^2,\qquad
 Z=w_g+\dd\log\tR .
\end{equation}
The same $w_g$ is obtained from \eqref{eq:tail}. We have matched $q,r',w_g$ at the join. The affine-level connection $w$ and the shear may jump.

\emph{Step 2: moving limits.} For a smooth family of one-forms $\beta_s$ on the sphere, $\dd_x\int_0^{T(x)}\beta_s\,\dd s=\int_0^{T}\dd\beta_s\,\dd s+\dd T\wedge\beta_T$, so Stokes' theorem gives
\begin{equation}\label{eq:movstokes}
 \int_{\sph}\int_0^{T(x)}\dd\beta_s\,\dd s=-\int_{\sph}\dd T\wedge\beta_T .
\end{equation}
Integrate \eqref{eq:cross} up to $T(x)$ and over the sphere. Since $r^2\dv_q w\,\dd\Omega_\gamma=\dd_x(*_q w)$ and $\dd T\wedge *_q w=q(k_T,w)\,\dd A_q$, \eqref{eq:movstokes} turns the divergence into $-\av{\tR^2 w\cdot k_T}$, with $w$ at $s=T$.

\emph{Step 3: the curvature.} We claim
\begin{equation}\label{eq:movcurv}
 \av{\int_0^T r^2K_q\,\dd s}
  =\av{T\tR^2 K_{q_1}-\tR^2\big(\theta|k_T|^2-(qB)(k_T^\sharp,k_T^\sharp)\big)} .
\end{equation}
Take a parallel coframe on $0\le s\le T(x)$ and its relative connection form $\eta$ from Lemma~\ref{lem:eta}. By \eqref{eq:gb} and \eqref{eq:movstokes} with $\beta=\eta$, the left side before division by $4\pi$ is $\int T\,\dd\Omega_\gamma+\int k_T\wedge\eta_T$. Let $\eta_g$ be the relative connection form of $q_1$ for the frame $e_i(T(x),x)$, so that $K_{q_1}\dd A_{q_1}=\dd\Omega_\gamma-\dd\eta_g$ and $\int k_T\wedge\eta_g=-\int T\,\dd\eta_g=\int T(K_{q_1}\dd A_{q_1}-\dd\Omega_\gamma)$. Two things separate $\eta_g$ from $\eta_T$. The derivative of the frame along the graph adds $k_T$ times a function, which drops out after wedging with $k_T$. The connection changes by \eqref{eq:dGamma}, which in a $q_1$-orthonormal frame adds $B_{12}k_i+B_{i2}k_1-B_{i1}k_2$ in component $i$, with $k=k_T$ and both indices lowered. Wedging on the left with $k_T$ gives
$k_T\wedge(\eta_g-\eta_T)=(\theta|k_T|^2-(qB)(k_T^\sharp,k_T^\sharp))\,\dd A_{q_1}$,
and \eqref{eq:movcurv} follows.

\emph{Step 4: assembly.} By \eqref{eq:graph} and \eqref{eq:movcurv}, the angular and curvature terms remaining in $\av{\tR^2p_g}$ are
\[
 \av{\tR^2\left(-T K_{q_1}+w_g\cdot k_T+\tfrac12\theta |k_T|^2\right)} .
\]
The graph Laplacian integrates to zero. Use $\tR^2 K_{q_1}=1-\Delta_\gamma\log\tR$ and add the other terms in twice the observed energy. In the round metric the angular integrand in addition to $u$ becomes
\[
 -u\Delta_\gamma\log\tR+
 (Z-\dd\log\tR)\cdot k_T+\frac{|k_T|^2}{\tR}
 +\tR\dv_\gamma Z+\frac{\tR}3|Z|^2 .
\]
Integrating the derivatives by parts and using $\dd\tR-k_T=\dd u$ gives the average of
\begin{equation}\label{eq:terminalcost}
 \frac{|\dd u|^2}{\tR}-Z\cdot\dd u+\frac{\tR}3|Z|^2
 =\int_T^\infty\left|\frac{\tR^2 Z}{(s+u)^2}-\frac{\dd u}{s+u}\right|^2\,\dd s .
\end{equation}
The cosmological contribution follows from
$\tR^3-3\int_0^T r^2\,\dd s=u^3+3\int_0^T((s+u)^2-r^2)\,\dd s$.
Finally \eqref{eq:tangent} gives $\av{u^3}\ge\av{r_i^2}^{3/2}$.
\end{proof}

\section{Transport of a pair of axes}\label{sec:coframe}

We now work on $0\le s<\infty$ with abstract characteristic data in a round sky, without reference to a spacetime. Take affine $s$ from $S_0$ with
\begin{equation}\label{eq:optend}
 E=s\Id+A_\infty+O(s^{-1}),\qquad w=O(s^{-1}),\qquad
 \int_0^\infty r^2 e\,\dd s<\infty .
\end{equation}
The metric and coframe are related by
\begin{equation}\label{eq:E}
 q=E^*\gamma E,\qquad E'=EB,\qquad E/s\longrightarrow\Id .
\end{equation}
Thus $E$ is the parallel coframe \eqref{eq:parallel} normalized at infinity; it maps the tangent space of the generator labels to that of the sky at the same point. We require $|\nabla_x^k\partial_s^m(E-s\Id-A_\infty)|\le C_k(1+s)^{-1-m}$ for $m\in\{0,1,2\}$ and $k\ge0$, smooth angular decay of $w$ with $|w|\le C(1+s)^{-1}$, and an integrable majorant for the last integral in \eqref{eq:optend}. For a smooth end $q=s^2\gamma+s q_{(1)}+O(1)$ with these differentiated orders, solve $(E/s)'=(E/s)(B-s^{-1}\Id)$ from infinity. The coefficient is $-s^{-2}\gamma^{-1}q_{(1)}/2+O(s^{-3})$, so \eqref{eq:optend} holds with $A_\infty=\gamma^{-1}q_{(1)}/2$. Both metrics in \eqref{eq:E} solve the same first-order equation with identical leading coefficient.

\begin{definition}\label{def:class}
A \emph{one-break characteristic datum} consists of a round sky $(\sph,\gamma)$, a smooth function $T>0$ on the sphere or $T\equiv+\infty$, piecewise fields $E,w,j,J_m,e$ on $[0,\infty)\times\sph$ with separate one-sided traces at a finite break, with $q,B,\theta,r$ computed from $E$, and a smooth (or continuous) function $p_0$ on the sphere, such that:
\begin{enumerate}
\item[(D1)] on each of $\{s\le T(x)\}$ and $\{s\ge T(x)\}$ the fields are smooth up to $s=T(x)$ and satisfy \eqref{eq:cone}--\eqref{eq:mom};
\item[(D2)] $E$, $r'$ and the graph connection $w-B^*\dd T$ are continuous across $s=T(x)$;
\item[(D3)] \eqref{eq:optend} and \eqref{eq:E} hold with the differentiated bounds stated after \eqref{eq:E}.
\end{enumerate}
We write $\Dc$ for this class, call $s=T(x)$ the break, and put $r_i=r(0,\cdot)$, $\rad=\av{r_i^2}^{1/2}$, with $\En_*$ defined by \eqref{eq:flat}.
\end{definition}

The appended fields of Section~\ref{sec:obs} form a datum of class $\Dc$ with the break at the terminal graph and $p_0=p|_{S_0}$. Indeed on the appended end take $E=(s+u)\Id$ and solve backwards through $T$; by construction $q$, $r'$ and $w_g$ are continuous there. A smooth complete sheet satisfying \eqref{eq:optend} is of class $\Dc$ with $T\equiv\infty$. Equation \eqref{eq:cross} is not part of the definition.

The determinant of $E$ is $r^2>0$. The matrix $E'E^{-1}$ is symmetric for the round metric, or equivalently $E^*E'=E'^*E$ in an orthonormal frame. It follows that $A_\infty$ is symmetric. Let
\[
 u=\tfrac12\tr A_\infty,\qquad r=s+u+O(s^{-1}).
\]
On the appended data this is the earlier $u$. By \eqref{eq:focus} and (D2), $r$ is concave with $r'\to1$, so \eqref{eq:tangent} holds for every datum of class $\Dc$, with this $u$ and $\rad$. Also $j=O(s^{-4})$ by \eqref{eq:focus}. With $N=E/r$ put
\[
 \cw=N h^{-1}w,\qquad |\cw|_\gamma^2=|w|_h^2.
\]

The main estimate is the following theorem. It involves the comparison length $a$, the impact one-form $b$ and the complex constant $\zeta$ introduced in Section~\ref{sec:test}, subject to the two fitting conditions \eqref{eq:fit}; the nonnegative expressions $\mC$, $\mG$ are defined in \eqref{eq:first} and \eqref{eq:G}, and $\mJ$, $M$ in \eqref{eq:J}--\eqref{eq:M}.

\begin{theoremA}\label{thm:abstract}
For every datum of class $\Dc$ there exist $a>0$, a smooth one-form $b$ with $\max|b|<3\sqrt3\,a/2$ and $\zeta\in\Cm$ satisfying \eqref{eq:fit}. For every such triple
\begin{equation}\label{eq:squares}
 2\En_*-\rad=\frac{(a-\rad)^2}{2a}+\frac a2|\zeta|^2+
       \av{r_i^2 p_0+\mC+\mG+\frac{|M^-|^2}L},\qquad \mC,\mG\ge0 .
\end{equation}
Consequently, if $p_0\ge0$ then $2\En_*\ge\rad$. Equality holds if and only if, for one and then for every such triple,
\[
 a=\rad,\quad \zeta=0,\quad p_0=0,\quad M=0,\quad \mJ E=0,\quad
 j=e=0,\quad J_m=0,\quad \cw=\cw_*,
\]
where $\mJ E=0$ includes its atom at the break and $\cw_*$ is defined in \eqref{eq:comparison}.
\end{theoremA}

The proof occupies Sections~\ref{sec:coframe}--\ref{sec:degree} and is completed at the end of Section~\ref{sec:degree}. It uses only \eqref{eq:cone}--\eqref{eq:mom}, (D2) and \eqref{eq:optend}. The break enters only through the jump relations of Lemma~\ref{lem:transport} and the atom in \eqref{eq:twist}. If $[B]=0$ at the break, there is no atom and $E$ is $C^{1,1}$ jointly in $(s,x)$; the proof then applies verbatim to fields that are smooth off finitely many smooth graphs $s=T_i(x)$, with $E$ jointly $C^{1,1}$, $w$ continuous and \eqref{eq:cone}--\eqref{eq:mom} almost everywhere. In that \emph{atom-free} case the fixed points of Section~\ref{sec:degree} are of class $C^{2,\alpha}$, which suffices for every step, and Theorems~\ref{thm:abstract} and~\ref{thm:fit} hold with $b$ of class $C^{2,\alpha}$ in place of smooth. In this extension the vanishing conditions for the matter fields hold almost everywhere, hence up to each one-sided trace wherever the fields are smooth up to the graph.

From here on identify sky vectors and covectors by $\gamma$ and use it for unmarked norms and transposes. Let $J$ be positive rotation by $\pi/2$. Use $\nabla$ for the round connection in angular expressions and $\dd^\nabla$ for covariant exterior differentiation. Define
\[
 \mathcal L E=-J\,\frac{\dd^\nabla E}{\dd\Omega_\gamma},
 \qquad \mathcal L(\phi\Id)=\nabla\phi .
\]

\begin{lemma}\label{lem:transport}
For a datum of class $\Dc$ the momentum equation and focusing give
\begin{align}
 \mathcal L E(s)&=r\cw-E(s)\int_s^\infty(2Bh^{-1}w-h^{-1}J_m)\,\dd t,\label{eq:transport}\\
 -(\rho h^{-1})'&=B h^{-1}B^*+j h^{-1}.\label{eq:rho}
\end{align}
Equation \eqref{eq:transport} holds on both sides of the break. Angular integration by parts in this equation produces no term on the break.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:eta} to the normalized coframe $E$ on each side of the break. Use $*_q w=\iota_{h^{-1}w}\dd\Omega_\gamma$ and $(h^{-1})'=(2\rho\Id-2B)h^{-1}$. By \eqref{eq:etaprime},
\[
 (\eta-*_q w)'=\iota_{\,2Bh^{-1}w-h^{-1}J_m}\dd\Omega_\gamma .
\]
The right side is integrable by \eqref{eq:optend} and \eqref{eq:cone}; in particular
$|J_m|_h\le 2\sqrt{j}\,r\sqrt e$. Since $\eta\to0$ and $*_q w\to0$ at infinity, integration on the outer interval gives
\begin{equation}\label{eq:etaint}
 \eta=\iota_{\,h^{-1}w-\int_s^\infty(2Bh^{-1}w-h^{-1}J_m)\,\dd t}
          \dd\Omega_\gamma .
\end{equation}
The torsion equation $\dd^\nabla E=-\eta\wedge J E$ turns \eqref{eq:etaint} into \eqref{eq:transport}. For \eqref{eq:rho}, use $\rho'=-\rho^2-\sigma^2-j$ and $(B-\rho\Id)^2=\sigma^2\Id$.

It remains to continue \eqref{eq:etaint} through the break. Write $[\cdot]$ for outer minus inner trace. By (D2),
\[
 [E]=0,\quad [E']=E[B]=SE,\quad [w]=[B]^*\dd T,\quad [r']=0 ,
\]
where $S=E[B]E^{-1}$ is symmetric and trace free for $\gamma$, because $[B]$ is so for $q$ and $\tr[B]=[\theta]=0$. At constant $s$ the jump of the angular derivative of $E$ is $-[E']\otimes\dd T$, so $[\mathcal L E]=J[E']J\nabla T=JSEJ\nabla T$. In dimension two $JEJ=-\cof E$ and $JS=-SJ$, hence
\[
 [\mathcal L E]=S\cof(E)\nabla T=r^2SE^{-*}\nabla T=E h^{-1}[B]^*\dd T=[r\cw],
\]
using $q^{-1}B^*=Bq^{-1}$. By the torsion equation the same computation gives $[\eta]=[*_q w]$, so $\eta-*_q w$ is continuous and \eqref{eq:etaint} holds also on the inner interval. Continuity of $E$ precludes a measure on the break in its first weak angular derivative.
\end{proof}

In later radial integrations the second derivative $E''$ includes the atom $[E']\delta_T$ when present. Its coefficient after right multiplication by $E^{-1}$ is $S$, symmetric and trace free. In particular
\begin{equation}\label{eq:twist}
 E'' E^{-1}\text{ is symmetric},\qquad
 \tr(E''E^{-1})=-2j .
\end{equation}
On the smooth intervals this follows by differentiating $E'E^{-1}$ and using \eqref{eq:focus}. All pairings with an atom below have continuous test functions. Equivalently one can integrate by parts on each side and retain the internal fluxes.

\section{The comparison identity}\label{sec:comparison}

\subsection{Testing against a family of rays}\label{sec:test}

The dimensionless potential $f$ and the radial speed $D$ below are those of null geodesics of unit Killing energy in Schwarzschild with horizon radius $a$. The comparison uses the same functions for all $\nu$ because we are estimating \eqref{eq:flat}. Take $a>0$ and a smooth sky one-form $b$, for now arbitrary subject to
\[
 d=|b|,\qquad d<d_c=3\sqrt3\,a/2 .
\]
In each direction define
\begin{align}
 R(0)&=a,\qquad f=1-a/R,\qquad
 R'=D=\sqrt{1-fd^2/R^2},\qquad g=RD,\label{eq:ray}\\
 k_a&=a/R^3,\qquad X=k_ab,\qquad \lambda=3ad^2/(2R^5),\label{eq:X}\\
 l(s)&=\int_0^s f/g^2\,\dd t,\qquad L=l(\infty),\qquad
 K_a=k_a-d^2 k_a'l,\qquad c=\lim_{s\to\infty}(R-s).\label{eq:kernels}
\end{align}
The symbols $R$, $k_a$, $K_a$ refer exclusively to the comparison; Gauss curvatures always carry a metric subscript. The speed is positive by the maximum of $f/R^2$ at $R=3a/2$. We have
\begin{align}
 f'&=k_ag,\quad g'=1-k_ad^2/2,\quad g''=\lambda g,\quad
 d^2 k_a'=-2\lambda g,\label{eq:id1}\\
 U&:=f''/2+3d^2k_a^2/4=f\lambda-k_ag',\label{eq:id2}\\
 c&=a-\int_a^\infty (D^{-1}-1)\,\dd R,\qquad
 L=\int_a^\infty\frac{f}{R^2D^3}\,\dd R .\label{eq:delay}
\end{align}
These follow by differentiation and change of variable in \eqref{eq:ray}. Differentiating the travel time $\int_a^R D^{-1}\,\dd R$ at fixed $s$ gives $R_d=-dDl$. Hence
\begin{equation}\label{eq:impactder}
 \partial_d(dk_a)|_s=K_a,\qquad \partial_d c=-dL .
\end{equation}
All radial functions of the impact depend on $b$ only through $d^2$ and are smooth in $d^2$ away from critical impact. Write $\bbs$ for the symmetric endomorphism $\xi\mapsto b(\xi)\,b^\sharp$ of the tangent plane, and put
\begin{equation}\label{eq:kernelmatrix}
 \mK=K_a\Id+k_a'l\,\bbs,\qquad
 \Lb=\frac{\lambda}{d^2}\big(d^2\Id-2\,\bbs\big)
    =\frac{3a}{2R^5}\big(d^2\Id-2\,\bbs\big).
\end{equation}
Both are polynomial in $b$ with coefficients smooth in $d^2$, and $\Lb$ is symmetric and trace free. If $H=\nabla b$ with $H_{ij}=\nabla_j b_i$, then $\partial_d k_a=(K_a-k_a)/d$ and $\nabla_j d=b^iH_{ij}/d$ give
\begin{equation}\label{eq:nablaX}
 \nabla X=(k_a\Id-k_a'l\,\bbs)H=\cof(\mK)\,H ,
\end{equation}
where $\cof$ of a symmetric endomorphism is its trace times $\Id$ minus itself.

Let $\cof E$ denote the derivative of the determinant for the Frobenius pairing, thus $\cof E=(\det E)E^{-*}$ at invertible $E$. This operation is linear in dimension two. Put
\begin{equation}\label{eq:comparison}
 Y=\int_0^s E^*X\,\dd t,\qquad V=q^{-1}Y,\qquad
 \cw_*=\tfrac r2 X-r E^{-*}B^*Y .
\end{equation}
Define the real quantity on each ray
\begin{equation}\label{eq:polynomial}
 \begin{split}
 \mathscr P(E)=\lim_{S\to\infty}\bigg\{S+2u-2a+
  \int_0^S\big[&-f\det E'+(f''/2-|X|^2/4)\det E\\
     &-\cof(\nabla X):E-X\cdot\cof(E')Y\big]\,\dd s\bigg\}.
 \end{split}
\end{equation}
This is a polynomial of degree two in the coframe and its first derivative apart from the prescribed leading asymptote. The first two terms in the integrand sum to $-1+O(s^{-2})$ by \eqref{eq:optend}. The remaining terms are integrable.

\begin{proposition}\label{prop:first}
With $\En_*$ defined by \eqref{eq:flat} one has
\begin{equation}\label{eq:first}
 \begin{split}
 2\En_*-\frac{a^2+\rad^2}{2a}
 &=\av{r_i^2p_0+\mC+\mathscr P(E)+\int_0^\infty fjr^2\,\dd s},\\
 \mC&=\int_0^\infty\big\{|\cw-\cw_*|^2+
            r^2(e-J_m(V)+j|V|_q^2)\big\}\,\dd s\ \ge0.
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
Pair \eqref{eq:transport} with $X$. Angular integration by parts on the left gives
$\av{X\cdot\mathcal L E}=-\av{\cof(\nabla X):E}$.
Integrate over $s$ and exchange the order in the integral to the future. This gives
\[
 -\av{\int_0^\infty\cof(\nabla X):E\,\dd s}
 =\av{\int_0^\infty(2\cw\cdot\cw_*+r^2J_m(V))\,\dd s}.
\]
The exchange is justified by $E^*X=O(s^{-2})$ and the integrable tail in \eqref{eq:transport}. On expanding the current square, \eqref{eq:rho} gives
\[
 |\cw_*|^2=\tfrac14 r^2|X|^2+
 X\cdot\cof(E')Y-jr^2|V|_q^2-(\rho\,Y\cdot h^{-1}Y)' .
\]
In detail the quadratic term in $Y$ uses $Bh^{-1}B^*$, and differentiating $Y$ in the last term converts $-B^*$ in the cross term to $2\rho\Id-B^*=\cof B$. Use $\cof(E')=\cof(E)\cof(B)$. The differentiated quantity has zero boundary values since $Y(0)=0$ and $Y(\infty)$ is finite. Substitution in the energy leaves $\mC$, the last two terms of the integrand of \eqref{eq:polynomial} and $-|X|^2\det E/4$. The cone bound \eqref{eq:cone} proves $\mC\ge0$.

Finally add zero in the form $f(\cof E:E''+2j\det E)/2$ by \eqref{eq:twist}. Use $(\det E)''=\cof E:E''+2\det E'$ and integrate by parts. The boundary expression $[f(\det E)'-f'\det E]/2$ has values $-r_i^2/(2a)$ at zero and $S+u-3a/2+o(1)$ at the cutoff $S$. Combining with $u$ and the subtraction on the left of \eqref{eq:first} gives precisely \eqref{eq:polynomial}.
\end{proof}

\subsection{Factoring the radial expression}\label{sec:radial}

A real matrix on an oriented Euclidean plane acts by $\xi\mapsto N^+\xi+N^-\bar\xi$, where
\[
 N^+=(N_{11}+N_{22}+i(N_{21}-N_{12}))/2,\qquad
 N^-=(N_{11}-N_{22}+i(N_{21}+N_{12}))/2 .
\]
Then $\det N=|N^+|^2-|N^-|^2$. We use simultaneous changes of the oriented frame on both sides, under which $N^+$ is invariant and $N^-$ is multiplied by a unimodular factor. In particular $H^+=(\dv b+i* \dd b)/2$.

Define, with the kernels \eqref{eq:kernelmatrix},
\begin{equation}\label{eq:J}
 \mJ E=E''+\Lb E=E''+\frac{3a}{2R^5}\big(d^2\Id-2\,\bbs\big)E ,
\end{equation}
\begin{equation}\label{eq:M}
 \mT=\int_0^\infty\mK E\,\dd s
    =\int_0^\infty\big(K_a\Id+k_a'l\,\bbs\big)E\,\dd s,\qquad
 M=L H+\mT-\Id .
\end{equation}
These are manifestly polynomial in $b$, with coefficients smooth in $d^2$ and in $x$, so they need no frame and are continuous at $b=0$. In an oriented basis of a tangent plane with $b=d\,e^1$ at that point they read $\mJ E=(E_1''-\lambda E_1,\,E_2''+\lambda E_2)$ and $\mT=(\int k_aE_1,\int K_aE_2)$ by rows. Write
\[
 \alpha=E^+,\qquad \beta=E^-,\qquad
 A_0=(\mJ E)^+=\alpha''+\Lb^-\bar\beta,\qquad
 B_0=(\mJ E)^-=\beta''+\Lb^-\bar\alpha ,
\]
where $\Lb^-=-\tfrac{3a}{2R^5}(b_1+ib_2)^2$, since the symmetric trace-free $\Lb$ is purely antilinear.
Introduce a scalar operator $\mA$ and a Hermitian form $\mQ$ antilinear in its first entry,
\begin{align}
 \mA&=g^{-1}\partial_s\left(\frac{g^2}f\partial_s(\,\cdot\,/g)\right)
       =\partial_s(f^{-1}\partial_s)-U/f^2 ,\label{eq:A}\\
 \mQ(F,G)&=\int_0^\infty\frac{g^2}f\overline{(F/g)'}(G/g)'\,\dd s,
 \qquad \mQ(F)=\mQ(F,F).\label{eq:Q}
\end{align}
The second expression for $\mA$ follows from \eqref{eq:id1}--\eqref{eq:id2}. Inverting $-\mA$ will mean zero endpoint values for the unknown divided by $g$.

The variable $l\in[0,L]$ of \eqref{eq:kernels}, with $\dd l=(f/g^2)\,\dd s$, makes this explicit. It turns \eqref{eq:Q} into the Dirichlet integral $\int_0^L\overline{\partial_l(F/g)}\,\partial_l(G/g)\,\dd l$ and the equation $-\mA v=A_0$ into $-\partial_l^2(v/g)=(g^3/f)A_0$. Let
\[
 G_L(l_1,l_2)=\frac{l_<(L-l_>)}L,\qquad l_<=\min(l_1,l_2),\quad l_>=\max(l_1,l_2),
\]
be the piecewise-linear Dirichlet kernel of $-\partial_l^2$ on $[0,L]$. Then
\begin{equation}\label{eq:green}
 v=(-\mA)^{-1}A_0,\qquad z=(-\mA)^{-1}B_0,\qquad
 \frac vg(s)=\int_0^\infty G_L\big(l(s),l(t)\big)\,g(t)A_0(t)\,\dd t ,
\end{equation}
and likewise for $z$. The smooth part of the source is bounded at zero and $O(s^{-3})$ at infinity, so $v,z$ are $O(s^2)$ at zero and constant plus $O(s^{-1})$ at infinity, with differentiated orders. The atom $[E']\delta_T$ of the source at the break pairs against the continuous kernel $G_L$; it leaves $v/g$ continuous with a jump in its first derivative. The harmonic ramp
\begin{equation}\label{eq:ramp}
 H_0=g\,l/L,\qquad H_0/g=0\text{ at } l=0,\quad H_0/g=1\text{ at } l=L,
\end{equation}
is the remaining solution of $\mA H_0=0$. Its Dirichlet energy $\mQ(H_0)=1/L$ is the capacity of the two endpoints of $[0,L]$, and $\mQ(H_0,v)=[v/g]_0^L/L=0$ for every Dirichlet solution. In the proof below the naive primitive of the first row of $\mJ E$ misses the far Dirichlet condition by the first row of $\mT-\Id$; the ramp corrects it, and its capacity $1/L$ produces the term $-\det M/L$ in \eqref{eq:greenresult}.

\begin{proposition}\label{prop:green}
The following identity holds on each ray,
\begin{equation}\label{eq:greenresult}
 \mathscr P(E)=\mQ(z)-\mQ(v)-\frac{\det M}{L}
                +c-a-\dv b+L\det H .
\end{equation}
The average of the last three terms is zero for every smooth subcritical $b$.
\end{proposition}

\begin{proof}
Both sides of \eqref{eq:greenresult} are continuous in $b$ at each sky point, so it suffices to take $d>0$ there. At that single point choose the oriented orthonormal basis with $b=d\,e^1$, write $x=E_1$, $y=E_2$ for the rows of $E$, and denote the determinant of two rows by their wedge. Thus $\mJ E=(D_1x,D_2y)$ with $D_1=\partial_s^2-\lambda$, $D_2=\partial_s^2+\lambda$. Set
\[
 I_x=\int_0^s k_ax\,\dd t,\qquad
 C_x=(\mT_1-e^1)/L,\qquad V_x=fx-gI_x+C_xgl .
\]
Then
\begin{align}
 (V_x/g)'&=f(x/g)'+C_xf/g^2,\qquad \mA V_x=D_1 x,\label{eq:primitive}\\
 D_2 V_x&=f D_1x+k_a(gx'-g'x+C_x)+2\lambda V_x=\mathfrak P x+C_xK_a,\notag\\
 \mathfrak P x&=(fx')'+Ux+d^2 k_a'I_x .\label{eq:P}
\end{align}
For the first line the terms containing $x$ from $f'$ and $I_x'$ cancel. The second follows by differentiating once more, using $2\lambda g=-d^2 k_a'$. At zero $V_x=O(s^2)$. At infinity
\begin{equation}\label{eq:Vx}
 V_x=A_{\infty,1}-c e^1-C_x+O(1/s).
\end{equation}
In fact $g=s+c+O(1/s)$, $gl=L(s+c)-1+O(1/s)$, and
$g\int_s^\infty k_ax\,\dd t=a e^1+O(1/s)$ cancels the constant in $fx-x$. Hence $V_x/g$ vanishes at both ends and $V_x=\mA^{-1}D_1 x$. Without the ramp term $C_xgl=C_xLH_0$ the primitive $fx-gI_x$ would have far value $(e^1-\mT_1)$ for its quotient by $g$.

The quadratic part of the integrand in \eqref{eq:polynomial} is
\[
 -fx'\wedge y'+(f''/2-d^2 k_a^2/4)x\wedge y-d^2 k_a I_x\wedge y' .
\]
Integrate the two $y'$ terms by parts to obtain the bulk term $\mathfrak Px\wedge y$. By \eqref{eq:P} the integral of the quadratic part to $S$ is therefore
\begin{align*}
 &\left[-fx'\wedge y-d^2 k_a I_x\wedge y+V_x'\wedge y-V_x\wedge y'\right]_0^S\\
 &\hspace{55pt}+\int_0^S V_x\wedge D_2y\,\dd s-C_x\wedge\int_0^S K_ay\,\dd s .
\end{align*}
The bracket is $-S-2u+a+c+C_x\wedge e^2+o(1)$ by \eqref{eq:Vx}. In particular the flux of $V_x$ at infinity must be retained. The two terms containing $C_x$ combine to the capacity term $-C_x\wedge(\mT_2-e^2)=-\det(\mT-\Id)/L$. Add the counterterms from \eqref{eq:polynomial} and its linear part. This gives
\[
 \mathscr P(E)=\int_0^\infty V_x\wedge D_2 y\,\dd s+
     c-a-\frac{\det(\mT-\Id)}L-H_1\wedge\mT_2-\mT_1\wedge H_2 .
\]
Here the integrated linear part $-\cof(\nabla X):E$ equals $-H_1\wedge\mT_2-\mT_1\wedge H_2$ by \eqref{eq:nablaX}. Expanding $\det M=L^2\det H+L\big(H_1\wedge(\mT_2-e^2)+(\mT_1-e^1)\wedge H_2\big)+\det(\mT-\Id)$ and using $H_1\wedge e^2+e^1\wedge H_2=\dv b$ gives the last four terms of \eqref{eq:greenresult}. For the integral, self-adjointness of the scalar inverse, visible in the symmetric kernel $G_L$ of \eqref{eq:green}, lets us symmetrize the wedge by applying the inverse to either row of $\mJ E$. The resulting pairing is half the polarization of the determinant. The complex components thus give
$\re\int_0^\infty(-\bar v A_0+\bar z B_0)\,\dd s=\mQ(z)-\mQ(v)$.

Finally consider the radial change of the tangent vector $b^\sharp$ to
$W=\sqrt{2(a-c)/d^2}\, b^\sharp$. Its Jacobian on each tangent plane is $L$ by \eqref{eq:impactder}, including at $d=0$ by continuity. It commutes with parallel transport, so $\det\nabla W=L\det H$. Commuting two derivatives on the unit sphere gives $\dv\big((\dv W)W-\nabla_W W\big)=2\det\nabla W-|W|^2$, whose integral is \emph{Bochner's integral identity}
\begin{equation}\label{eq:bochnerint}
 \int_{\sph}\big((\dv W)^2-\tr(\nabla W)^2\big)\,\dd\Omega_\gamma
 =\int_{\sph}|W|^2\,\dd\Omega_\gamma .
\end{equation}
Since $(\dv W)^2-\tr(\nabla W)^2=2\det\nabla W$ in dimension two and $|W|^2=2(a-c)$, the average of $c-a+L\det H$ vanishes, and so does that of $\dv b$. No hypothesis that $\dd b=0$ has entered.
\end{proof}

\subsection{The two mean values}\label{sec:means}

The negative contribution $-|M^+|^2/L$ in \eqref{eq:greenresult} suggests trying to make $M^+=0$. There is a difficulty with each of its two real components. The divergence and the scalar curl both have mean zero. In particular the symmetry of $E'E^{-1}$ does not imply symmetry of the coframe after passage through two regions of noncommuting shear. Allow instead a complex constant $\zeta$ and require
\begin{equation}\label{eq:fit}
             \boxed{\av{c}=\av u,\qquad M^+=\zeta .}
\end{equation}
We prove existence in the next section. First we show why these conditions suffice.

Put
\[
 \mu=\beta/\alpha,\qquad \varpi=1-|\mu|^2,\qquad
 h_0=r\sqrt f,\qquad \omega=\im(\bar\mu\mu')/\varpi,\qquad
 \mathfrak D=\partial_s-i\omega .
\]
Since $r^2=\varpi|\alpha|^2>0$, these definitions are regular on the open ray. We have
\begin{equation}\label{eq:slots}
 A_0=\bar\mu B_0-j\varpi\alpha,\qquad \sigma=|\mu'|/\varpi .
\end{equation}
Indeed $(\mJ E)E^{-1}=E''E^{-1}+\Lb$ is symmetric of trace $-2j$ by \eqref{eq:twist}, since $\Lb$ is symmetric and trace free. Its complex-linear component is $(A_0\bar\alpha-B_0\bar\beta)/r^2$. The antilinear component of $E'E^{-1}$ is $(\beta'\alpha-\alpha'\beta)/r^2$, which has modulus $\sigma$.

Use the ramp \eqref{eq:ramp} to vary the far endpoint of the Green solution,
\[
 \widehat v=v+\zeta H_0,\qquad Y_0=\sqrt\varpi\,\widehat v.
\]
Define a nonnegative expression
\begin{equation}\label{eq:G}
 \begin{split}
 \mG={}&\mQ(z-\mu\widehat v)+\int_0^\infty\frac1f
    \bigg\{ h_0^2|\mathfrak D(Y_0/h_0)|^2\\
  &\hspace{24pt}+\frac34\left[\left(\frac{f'}f\right)^2+
              \frac{d^2 k_a^2}f\right]|Y_0|^2
           +j\left|Y_0+fr\frac{\alpha}{|\alpha|}\right|^2\bigg\}\,\dd s .
 \end{split}
\end{equation}

\begin{theorem}\label{thm:squares}
For a datum of class $\Dc$ and a triple $(a,b,\zeta)$ satisfying \eqref{eq:fit}, the energy of \eqref{eq:flat} satisfies the identity \eqref{eq:squares} of Theorem~\ref{thm:abstract}.
\end{theorem}

\begin{proof}
Since $\mQ(H_0,v)=[v/g]_0^\infty/L=0$ and $\mQ(H_0)=1/L$ by \eqref{eq:ramp}, the part of \eqref{eq:greenresult} remaining after removal of the divergence is
\begin{equation}\label{eq:change}
 \mQ(z)-\mQ(\widehat v)+|M^-|^2/L .
\end{equation}
The new boundary value will contribute twice, once in testing the equation and once in changing the weight in the quadratic form.

\paragraph{The mean flux.}
By \eqref{eq:id1}, $(gl)''=\lambda gl+k_a$, so \eqref{eq:kernelmatrix} gives $(gl)''\Id+gl\,\Lb=\mK$. Integrating $H_0\mJ E$ by parts twice therefore gives
\begin{equation}\label{eq:moment}
 \int_0^\infty H_0\mJ E\,\dd s
           =(\mT-\Id)/L+c\Id-A_\infty .
\end{equation}
Indeed $H_0=O(s^2)$ at zero, and $H_0=s+c-1/L+O(1/s)$ at infinity, where $H_0 E'-H_0'E$ tends to $(c-1/L)\Id-A_\infty$. The complex-linear component of $A_\infty$ is $u$ by symmetry. Integration against $H_0$ with the original zero traces gives
\[
 \lim_{s\to\infty}\frac{g^2}f\Big(\frac{\widehat v}g\Big)'=
 -\int_0^\infty H_0 A_0\,\dd s+\zeta/L
 =H^++u-c .
\]
This function has zero mean by \eqref{eq:fit} and Stokes' theorem. The limiting value of $\widehat v/g$ is constant. Hence the boundary term vanishes \emph{after averaging} when testing $-\mA\widehat v=A_0$ against $\widehat v$. Using \eqref{eq:slots} we obtain
\begin{equation}\label{eq:crossG}
 \av{\mQ(\widehat v)}
 =\av{\int_0^\infty\overline{\widehat v} A_0\,\dd s}
 =\av{\mQ(\mu\widehat v,z)-\int_0^\infty j\overline{\widehat v}\varpi\alpha\,\dd s}.
\end{equation}
The second integration has zero flux on each ray since $\mu\widehat v=O(1)$ and $(g^2/f)(z/g)'$ is bounded at infinity.

\paragraph{The remaining endpoint.}
Set $\delta=h_0'/h_0-g'/g$. Pointwise in the interior the difference of the integrands of $\mQ(\widehat v)-\mQ(\mu\widehat v)$ is
\[
 \frac1f\left\{|(\mathfrak D-g'/g)Y_0|^2-\sigma^2 |Y_0|^2\right\}.
\]
This follows by expanding with $\varpi'=-2\re(\bar\mu\mu')$. We now use the \emph{Picone identity} with ground state $h_0=r\sqrt f$: insert $Y_0=h_0(Y_0/h_0)$, so that $|(\mathfrak D-g'/g)Y_0|^2=h_0^2|\mathfrak D(Y_0/h_0)|^2+h_0^2\delta(|Y_0/h_0|^2)'+\delta^2|Y_0|^2$, and integrate the mixed term $h_0^2\delta(|Y_0/h_0|^2)'/f$ by parts. The potential multiplying $|Y_0|^2/f$ becomes
\begin{align*}
 \delta^2-\frac f{h_0^2}(h_0^2\delta/f)'-\sigma^2
 &=\frac{g''}g-\frac{f'g'}{fg}-\frac{r''}r
    -\frac{f''}{2f}+\frac34(f'/f)^2-\sigma^2\\
 &=j+\frac34\big((f'/f)^2+d^2 k_a^2/f\big)
\end{align*}
by \eqref{eq:id1}, \eqref{eq:id2} and focusing. The boundary expression at the end of the integration is
\begin{equation}\label{eq:far}
 \left[\frac{\delta}f |Y_0|^2\right]_0^\infty
                   =(c-u+a/2)|\zeta|^2 .
\end{equation}
Indeed $h_0=s+u-a/2+O(s^{-1})$, $g=s+c+O(s^{-1})$ with the differentiated orders. At zero $f\asymp s$, $\delta=O(s^{-1})$, $Y_0=O(s^2)$. The displayed integrals converge at both ends, and $\delta$ is continuous through the break since $r'$ is. No derivative of the jumping shear is needed in this step.

Expand $\mQ(z-\mu\widehat v)$ using \eqref{eq:crossG}. The difference $\mQ(z)-\mQ(\widehat v)$ after averaging is the average of
\[
 \mQ(z-\mu\widehat v)+\mQ(\widehat v)-\mQ(\mu\widehat v)
       +2\re\int_0^\infty j\overline{\widehat v}\varpi\alpha\,\dd s .
\]
The matter terms, including $\int fjr^2$ in \eqref{eq:first}, combine to the last square of \eqref{eq:G} since $r=\sqrt\varpi|\alpha|$. The mean of \eqref{eq:far} is $a|\zeta|^2/2$ by the first equation of \eqref{eq:fit}. Combining \eqref{eq:first}, \eqref{eq:greenresult} and \eqref{eq:change} proves \eqref{eq:squares}.
\end{proof}

\section{Fitting the comparison on the whole sky}\label{sec:degree}

Fix a datum of class $\Dc$ and put $\bar u=\av u>0$. Keeping this number fixed, form the homotopy
\[
 E_t=(s+\bar u)\Id+t(E-(s+\bar u)\Id),\qquad 0\le t\le1 .
\]
These interpolants need not be coframes. They enter only in the moment $\mT_t$ of \eqref{eq:M}. Fix $C_E$ bounding $E_t-s\Id$ and its first covariant angular derivatives, on both sides of the break if present. Let
\begin{equation}\label{eq:homotopy}
 P_*=\av{1/L},\qquad
 \zeta=P_*^{-1}\av{(\mT_t^+-1)/L},\qquad
 \mathcal S=\frac{1+\zeta-\mT_t^+}{L}.
\end{equation}
Thus $\av{\mathcal S}=0$. We seek $\av c=\bar u$ and $H^+=\mathcal S$.

\paragraph{Banach setting.}
Fix $p>2$ and let $\cX_p=W^{1,p}(T^*\sph)\times\mathbb R$ and $\cX_0=C^0(T^*\sph)\times\mathbb R$, with the compact embedding $\cX_p\hookrightarrow\cX_0$; we write their elements as pairs $(a,b)$. The operator $\partial_+ b=(\dv b+i*\dd b)/2$, so that $H^+=\partial_+b$, has an inverse from the complex functions of mean zero in $L^p$ to the real one-forms in $W^{1,p}$, for $1<p<\infty$. This follows by solving two scalar Poisson equations, since the sphere has no harmonic one-forms. On the open set $\mathcal O\subset\cX_0$ of pairs with $a>0$ and $\max|b|<d_c$ consider
\begin{equation}\label{eq:map}
 \mathscr F_t(a,b)=(a-\av c+\bar u,\ \partial_+^{-1}\mathcal S),\qquad
 \mathscr F_t:\mathcal O\to\cX_p\hookrightarrow\cX_0 .
\end{equation}
Since \eqref{eq:kernelmatrix} is polynomial in $b$ with coefficients smooth in $(x,a,d^2)$, the Nemytskii maps $b\mapsto c,L,\mT_t$ are continuous, indeed $C^1$, from $C^0$ to $C^0$ on $\mathcal O$, including near $b=0$. Differentiation in the subcritical parameters is legitimate by \eqref{eq:delay} and the integrable tails of the kernels against $1+s$. In the finite case split at $T(x)$ to see smooth dependence in $x$; the first angular derivative has no moving-limit term since $E_t$ is continuous. Hence $\mathscr F_t$ is a compact homotopy on subdomains of $\mathcal O$ bounded away from zero scale, infinite scale and critical impact. Every fixed point is smooth by elliptic regularity, starting with $W^{1,p}$ and using the first-order equation.

\begin{lemma}[Photon-sphere delay]\label{lem:delay}
Write $\Delta_c=1-d^2/d_c^2$, $N_c=1+|\log\Delta_c|$, and use the radius as variable along the comparison ray,
\[
 s(R)=\int_a^R\frac{\dd y}{D(y)},\qquad l(R)=\int_a^R\frac{f(y)\,\dd y}{y^2D(y)^3},\qquad \dd s=\frac{\dd R}{D}.
\]
With absolute constants,
\begin{align}
 L&\asymp (a\Delta_c)^{-1},&
 s(2a)&\asymp aN_c,&
 1+(a-c)/a&\asymp N_c,\label{eq:crit}\\
 \int_a^\infty (k_a+K_a)\,\frac{\dd R}{LD}&\lesssim1,&
 \int_a^\infty (k_a+K_a)\,s(R)\,\frac{\dd R}{LD}&\lesssim a N_c .\label{eq:crit2}
\end{align}
Also for $\Delta_c$ sufficiently small,
\begin{equation}\label{eq:crit3}
               \int_a^\infty K_a\, s(R)\,\frac{\dd R}{LD}\gtrsim a N_c .
\end{equation}
\end{lemma}

\begin{proof}
Set $a=1$ by scaling. On $1\le R\le2$, $D^2\asymp\Delta_c+(R-3/2)^2$, while $D$ has a fixed positive lower bound above $2$. The estimates for $s(2)$ and $L$ follow by integrating $1/D$ and $f/(R^2D^3)$ across $3/2$.
For the intercept use \eqref{eq:delay}, whose tail is bounded in unit scale. For the normalized kernels use $K_a=k_a+d^2(-\partial_Rk_a)Dl$, $0\le l/L\le1$, and $s(R)\lesssim N_c+R$. In fact
\[
 \int_1^\infty(1+R) k_a\,\frac{\dd R}D\lesssim N_c,\qquad
 \int_1^\infty(1+R)(-\partial_Rk_a)\,\dd R\lesssim1,\qquad
                 \Delta_c N_c\lesssim1 .
\]
Finally $l/L$ is bounded below throughout $2\le R\le3$ near criticality, because the tail of $L$ above $2$ stays bounded. There $s\ge s(2)$, and $d^2\int_2^3(-\partial_Rk_a)\,\dd R$ is bounded below. This gives \eqref{eq:crit3} on restoring the scale.
\end{proof}

\begin{lemma}[A priori bounds]\label{lem:apriori}
There are $A_*<\infty$ and $\delta_*>0$, depending only on $\bar u$ and $C_E$, such that every fixed point $(a,b)\in\mathcal O$ of $\mathscr F_t$, for any $t\in[0,1]$, satisfies $\bar u\le a\le A_*$, $\Delta_c\ge\delta_*$ on the whole sky and $|\zeta|\lesssim1+C_E/\bar u$.
\end{lemma}

\begin{proof}
At a fixed point $a\ge\bar u$ because $c\le a$. The mean delay satisfies $\av{(a-c)/a}=1-\bar u/a\le1$. Thus $\av{N_c}\lesssim1$, and on at least half the sky the delay ratio is at most two. On this latter set $\Delta_c$ has a fixed positive lower bound by \eqref{eq:crit}, so $P_*\gtrsim a$. Equations \eqref{eq:homotopy} and \eqref{eq:crit2} give
\[
               |\zeta|\lesssim 1+(a+C_E)/P_*\lesssim1+C_E/\bar u .
\]

Let $\Sigma_d=2\re\mathcal S$ and $\Sigma_c=2\im\mathcal S$, the divergence and scalar curl of $b$. Let $x_0$ be a positive maximum of $d$. At this single point, where $d(x_0)>0$, use the orthonormal pair $e_1=b^\sharp/d$, $e_2=Je_1$, extended by parallel transport along the geodesics from $x_0$. Directional derivatives $\partial_{e_1},\partial_{e_2}$ of the sources hold $b$ parallel and treat $\zeta$ as constant on the sky. A derivative $\partial_{\rm rot}$ rotates $b$ towards $Jb$ at fixed $d$. The terms from $s\Id$ in $\mT_t^+$ are independent of this rotation. The derivatives of the remaining terms satisfy
\[
 |\partial_{e_1}\Sigma_d|+|\partial_{e_2}\Sigma_c|+|\partial_{\rm rot}\Sigma_d|+|\partial_{\rm rot}\Sigma_c|\lesssim C_E
\]
by \eqref{eq:crit2}, since rotating $\bbs$ in \eqref{eq:kernelmatrix} costs a bounded factor.
The sphere Bochner identity at $x_0$ is
\begin{equation}
 0\ge\tfrac12\Delta |b|^2
 =d^2+\Sigma_d^2+\Sigma_c^2+d(\partial_{e_1}\Sigma_d-\partial_{e_2}\Sigma_c)+\Sigma_c\,\partial_{\rm rot}\Sigma_d-\Sigma_d\,\partial_{\rm rot}\Sigma_c .              \label{eq:boch}
\end{equation}
Indeed $\nabla^i\nabla_i b^\sharp=b^\sharp+\nabla\Sigma_d+J\nabla\Sigma_c$. At the maximum $\nabla_{e_1} b^\sharp=\Sigma_c e_2,\ \nabla_{e_2} b^\sharp=\Sigma_d e_2$, so differentiating the sources costs no derivative in $d$. This proves $d_{\max}+|\Sigma_d|+|\Sigma_c|\lesssim C_E$ at the maximum. If the maximum is zero then $a=\bar u$.

The upper scale is now bounded. If $a\to\infty$, $d/a\to0$ uniformly and $0\le a-c=O(d^2/a)$ by the intercept quadrature, contradicting $\langle c\rangle=\bar u$. At a positive maximum approaching critical impact with $a$ confined to the resulting compact positive interval, the trace source is
\[
 \Sigma_d=\frac{2(1+\operatorname{Re}\zeta)}L
      -\int_a^\infty (k_a+K_a)\,s(R)\,\frac{\dd R}{LD}+O(C_E).
\]
By \eqref{eq:crit3} it would tend to $-\infty$, contradicting \eqref{eq:boch}. Hence all solutions have a common strictly subcritical gap.
\end{proof}

\begin{lemma}[Degree one]\label{lem:degree}
At $t=0$ the pair $(\bar u,0)$ is the only fixed point of $\mathscr F_0$ in $\mathcal O$, and the derivative of $\Id-\mathscr F_0$ there is the identity of $\cX_0$. Hence its Leray--Schauder index is one.
\end{lemma}

\begin{proof}
At $t=0$ the input $E_0=(s+\bar u)\Id$ is round, so $\mathcal S$ depends on $x$ only through $b$, and $\mT_0^+=\tfrac12\tr\mT_0$ depends only on $d$. All four source derivatives in \eqref{eq:boch} vanish, so $b=0$, and then $c=a$ forces $a=\bar u$. At $b=0$ one has $R=s+a$, $L=1/(2a)$, $c=a$, $\mK=k_a\Id$ and
\[
 \mT_0^+=\int_0^\infty\frac{a(s+\bar u)}{(s+a)^3}\,\dd s=1+\frac{\bar u-a}{2a},\qquad
 \zeta=\frac{\bar u-a}{2a},\qquad \mathcal S\equiv0
\]
for every $a$. All kernels are even in $b$, so $\partial_b c(a,0)=0$ and $\partial_b\mathcal S(a,0)=0$, while $\partial_a c(a,0)=1$ and $\partial_a\mathcal S(a,0)=0$. Thus the derivative of $\Id-\mathscr F_0$ at $(\bar u,0)$ is $(\dot a,\dot b)\mapsto(\dot a,\dot b)$.
\end{proof}

\begin{theorem}\label{thm:fit}
For every datum of class $\Dc$ there exist $a>0$, a smooth one-form $b$ with $\max|b|<d_c$, and $\zeta\in\Cm$ satisfying \eqref{eq:fit}.
\end{theorem}

\begin{proof}
Let $\mathcal O_*\subset\mathcal O$ be the bounded open set of pairs with $\bar u/2<a<2A_*$ and $\Delta_c>\delta_*/2$ on the whole sky, with $A_*,\delta_*$ from Lemma~\ref{lem:apriori}. On its closure $\mathscr F_t$ is a compact homotopy, and by Lemma~\ref{lem:apriori} it has no fixed points on $\partial\mathcal O_*$ for any $t$. The Leray--Schauder degree of $\Id-\mathscr F_t$ on $\mathcal O_*$ is therefore independent of $t$, and it equals one by Lemma~\ref{lem:degree}. Hence $\mathscr F_1$ has a fixed point, which is smooth and satisfies \eqref{eq:fit} with $\zeta$ from \eqref{eq:homotopy}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:abstract}]
Theorem~\ref{thm:fit} gives a fitted triple and Theorem~\ref{thm:squares} the identity \eqref{eq:squares} for every such triple; $\mC\ge0$ by Proposition~\ref{prop:first} and $\mG\ge0$ by \eqref{eq:G}. If $p_0\ge0$ every term on the right is nonnegative. Suppose equality. Then $a=\rad$, $\zeta=0$, $p_0=0$, $\mC=\mG=0$ and $M^-=0$, so $M=0$ by \eqref{eq:fit}. In \eqref{eq:G}, $f'=k_ag>0$ forces $Y_0=0$, hence $\widehat v=0$, then $j=0$ and $\mQ(z)=0$, so $z=0$. Hence $A_0=B_0=0$, that is $\mJ E=0$ including its atom. Vanishing of $\mC$ gives $\cw=\cw_*$ and $e=J_m(V)$, and \eqref{eq:cone} with $j=0$ gives $J_m=0$, $e=0$. Conversely these conditions for one triple give $v=z=\widehat v=0$, $\mG=\int fjr^2=0$, $\mC=0$, and \eqref{eq:squares} gives $2\En_*=\rad$.
\end{proof}

\section{Proof of the finite inequality}\label{sec:finish}

Apply Theorem~\ref{thm:abstract} to the appended fields, which form a datum of class $\Dc$ with $p_0=p|_{S_0}\ge0$ and the same $\rad$. In every uniformizing frame Lemma~\ref{lem:balance} gives
$2\En\ge\rad+\nu\rad^3$. Thus in any one frame
\[
 \En\ge \mathbf v\cdot\bD+m_\nu(\rad)\sqrt{1-|\mathbf v|^2},
                 \qquad |\mathbf v|<1 .
\]
Maximizing gives \eqref{eq:main}, including timelikeness without any assumption on the observed four-vector.

At equality choose its rest sky. Then $2\En=\rad+\nu\rad^3$, so Lemma~\ref{lem:balance} forces $2\En_*=\rad$, and the equality case of Theorem~\ref{thm:abstract} gives $a=\rad$, $\zeta=0$, $M=0$, $p_0=0$, $j=e=0$ and $\mJ E=0$ including the atom at the break. On the appended end $E=(s+u)\Id$, so \eqref{eq:J} gives $(s+u)\Lb=0$; since $\Lb$ has eigenvalues $\pm\lambda$ this forces $b=0$ in every direction. Now $E''=0$ globally. Equation \eqref{eq:moment} gives $A_\infty=a\Id$. Thus the metric is round in the normalized affine foliation. Since $X=0$, also $\cw_*=0$, so $\cw=\cw_*$ gives $w=0$, and $e=J_m=0$ was already obtained. The solution of \eqref{eq:cross} is exactly \eqref{eq:radial}. Conversely, for \eqref{eq:radial} one has $u=a$ and $Z=0$ on every terminal graph. Equation \eqref{eq:balance} gives the minimal energy, hence equality.

\paragraph{Sharpness of the coefficient.}
Increasing $\tau$ above $1/3$ adds a future causal vector. For the converse we give a family at \emph{each fixed} affine separation $T>0$ when $\nu=0$. Let $x_3=\bn^3$ be the third Cartesian component of the unit direction, $\phi=1+\eps x_3$ and $\varrho=\phi^2$ for $|\eps|<1$. Take
\[
  q=r^2\gamma,\qquad r=s+\varrho,\qquad Z=3\varrho^2\dd\log \phi/r^2,
  \qquad w=Z-\dd\log r,\qquad p_0=0 .
\]
Use zero matter in the three constraints. Focusing and momentum hold, and we integrate \eqref{eq:cross} for $p$. On every level
\[
 r^3 F_{1/3}= r+r^2p+r\,\dv_\gamma w+r|Z|_\gamma^2/3
             =1+2\eps^2-3\eps^2 x_3^2 .
\]
Indeed $w'=-2w/r-\dd\varrho/r^2$ and $Z'=-2Z/r$. After substitution the derivative of the middle expression is $|w+\dd\log r|^2_\gamma-|Z|^2_\gamma=0$. Initially its value is $\phi^2+\phi\Delta_\gamma \phi+2|\dd \phi|_\gamma^2$. Thus the frame is already at rest and
\begin{equation}\label{eq:quartic}
 \begin{split}
  2\En&=1+\eps^2,\qquad (2\En)^2-\rad^2=4\eps^4/5,\\
  2(\En_\tau-\En)&=(\tau-1/3)\av{r|Z|^2_\gamma}_{s=T}
     =(\tau-1/3)\left(\frac{6\eps^2}{(1+T)^3}+O_T(\eps^4)\right).
 \end{split}
\end{equation}
Every smaller coefficient fails even for the energy component. At the correct coefficient this example excludes a positive quadratic lower bound on the deficit in terms of the whole measured $Z$ at fixed separation. For a fixed $\nu>0$ first choose a strict flat violation. Scale all lengths by a small $\delta$, using the transverse equation with the given $\nu$. The flat terms scale by $\delta$, while the additional terms in the doubled energy and the target are of order $\delta^3$. This retains a finite positive separation.

For completeness, any such affine data occur on a cylinder in a smooth metric satisfying the stated one-direction condition there. On a product neighborhood use
\[
 -A\,\dd y^2-2\,\dd y\,\dd s+
 q_{ij}(\dd x^i-W^i\dd y)(\dd x^j-W^j\dd y),\qquad
 q W'=2w,\qquad A=2(\dv_q W-p)/\theta
\]
with coefficients independent of $y$. On $y=0$ the second normal is
$\partial_y+W-A\ell/2$. The two last formulas give the prescribed connection and transverse trace. The constraints then identify the required components of $\T$. This argument makes no energy claim away from the cylinder. This completes the proof of Theorem~\ref{thm:finite}.

\section{The Bondi inequality}\label{sec:bondi}

We treat translation charges first under an integral end hypothesis. We then use a smooth expansion to describe equality. The following uniformization lemma is shared with Section~\ref{sec:ads}.

\begin{lemma}\label{lem:unif}
Let $(\mathcal Y_0,\mathcal Y_1)$ be either $(W^{1,p}(\sph),W^{2,p}(\sph))$ with $p>2$, or $(C^{k,\alpha}(\sph),C^{k+1,\alpha}(\sph))$ with $k\ge0$, $0<\alpha<1$, and let $\mathcal W_6$ be the $L^2$-orthogonal complement of the conformal Killing fields of $\gamma$ in $\mathcal Y_1(T\sph)$. There are $\eps_0,C>0$ such that every metric $h$ with $\|h-\gamma\|_{\mathcal Y_0}<\eps_0$ can be written uniquely near $(0,0)$ as
\[
 h=e^{2\lambda_h}(\exp X_h)^*\gamma,\qquad
 \|\lambda_h\|_{\mathcal Y_0}+\|X_h\|_{\mathcal Y_1}\le C\|h-\gamma\|_{\mathcal Y_0},
 \qquad (\lambda_h,X_h)\in\mathcal Y_0\times\mathcal W_6 ,
\]
where the exponential map of $\gamma$ is taken pointwise and $\exp X_h$ is an orientation-preserving diffeomorphism.
\end{lemma}

\begin{proof}
Both $\mathcal Y_0$ and $\mathcal Y_1$ are Banach algebras embedded in $C^0$, and $\mathcal Y_1$ in $C^1$. Hence $(\lambda_h,X_h)\mapsto e^{2\lambda_h}(\exp X_h)^*\gamma$ is a smooth map from $\mathcal Y_0\times\mathcal W_6$ near $(0,0)$ to the symmetric tensors of class $\mathcal Y_0$, since it is a smooth function of the point, of $X_h$ and of $\nabla X_h$. Its differential at $(0,0)$ is $(\dot\lambda,\dot X)\mapsto 2\dot\lambda\gamma+\mathcal L_{\dot X}\gamma$. The trace-free part is the conformal Killing operator. Its adjoint kernel is zero because divergence-free trace-free tensors are real parts of holomorphic quadratic differentials and there are none on the sphere; in a stereographic chart the coefficient would be entire and $O(|z|^{-4})$. By elliptic regularity in either scale the operator is an isomorphism from $\mathcal W_6$ onto the trace-free tensors of class $\mathcal Y_0$, and the trace then determines $\dot\lambda$. The inverse function theorem gives the assertion.
\end{proof}

Throughout the rest of this section $\nu=0$ and the actual sheet extends to infinity. Near infinity use the luminosity radius $r$ in fixed generator labels, with $q=r^2h$, $\dd A_h=\dd\Omega_\gamma$. In this foliation set $\ell=\partial_r$ and take $p,w,2j,J_m,e$ in the corresponding frame. The parameter need not be affine. We consider the four-vector $\mathbf l=(1,\bn)$.

\begin{theorem}\label{thm:bondi}
Suppose that the initial, expansion and matter assumptions of Theorem~\ref{thm:finite} hold on every compact strip. Suppose also $h\to\gamma$ in distributions and, for some $p_*>2$ with $\cX_*=W^{1,p_*}(\sph,\gamma)$,
\begin{equation}\label{eq:integrable}
 \int_{r_0}^\infty r^2\big(\|\partial_r h\|_{\cX_*}^2+\|j\|_{\cX_*}+\|e\|_{L^1}\big)\,\dd r
                 <\infty .
\end{equation}
Use uniformizations aligned with the limiting sky. For every fixed $\tau$,
\begin{equation}\label{eq:limit}
 (E_B,\mathbf D_B)=\tfrac12\lim_{r\to\infty}\av{\mathbf l(r^2p+r)}
            =\lim_{r\to\infty}\bP_\tau(S_r),\qquad
 E_B\ge\sqrt{|\mathbf D_B|^2+\rad^2/4}.
\end{equation}
In a normalized Bondi--Sachs chart of the cut these are the four translation moments of $(r-\mathcal V)/2$, hence of the Bondi mass aspect when $(r-\mathcal V)/2$ converges in $L^1(\sph)$.
\end{theorem}

\begin{proof}
Write $\mathsf H=\|h-\gamma\|_{\cX_*}$, $\mathsf G=\|\partial_r h\|_{\cX_*}$, and $D=\nabla^\gamma$ in this section. The tail integral of $\mathsf G$ converges by Cauchy--Schwarz. The distributional limit identifies the limit in $\cX_*$. Thus $\mathsf H\le\int_r^\infty \mathsf G(t)\,\dd t$, $\sqrt r \mathsf H\to0$ and $\int \mathsf H^2\,\dd r\le4\int r^2\mathsf G^2\,\dd r$ by integration by parts. We use the bounded multiplication on $\cX_*\subset C^0$, also on the dual $\cX_*'$ by duality.

Primes here denote $r$-derivatives. Let $S=h^{-1}h'/2$, $z=r^2 p+r$, $\nabla_\ell\ell=\kappa\ell$. The nonaffine equations are
\begin{align}
 \kappa&=r(\tr(S^2)+2j)/2,\qquad \theta=2/r,\label{eq:lum1}\\
 (r^2 w)'&=r^2(-\dv_h S+\dd\kappa+J_m),\label{eq:lum2}\\
 z'+\kappa z&=1-K_h+\dv_h w+|w|_h^2+r\kappa+r^2e .\label{eq:lum3}
\end{align}
Indeed in the trace calculations preceding \eqref{eq:tangent} the three Ricci or Einstein components acquire respectively $\kappa\theta,-\dd\kappa,\kappa p$, since $\nabla_\ell n=w^\sharp-\kappa n$. This gives the displayed system.

The cone bound implies $\|J_m\|_2\le C r\|j\|_\infty^{1/2}\|e\|_1^{1/2}$, so
$\int r(\|\kappa\|_{\cX_*}+\|J_m\|_2)\,\dd r<\infty$.
Since $\|\dv_h S\|_2\le C \mathsf G$, \eqref{eq:lum2} gives $\mathsf W=\|w\|_2\in L^2(\dd r)$ and $\sqrt r \mathsf W\to0$. The $\dd\kappa,J_m$ terms contribute $O(1/r)$. For $\mathsf G$ use the majorant $v=r^{-2}\int_{r_0}^r t^2\mathsf G(t)\,\dd t$. Multiplying $v'+2v/r=\mathsf G$ by $rv$ gives $\tfrac32\int v^2\le\int rv\mathsf G$ on every finite interval from $r_0$. Splitting the integral defining $v$ at a fixed large radius and applying Cauchy--Schwarz on the tail gives the little-oh estimate.

For $\hat h=h-\gamma$ one has
\begin{equation}\label{eq:dual}
 \|K_h-1-\tfrac12 D^A D^B \hat h_{AB}\|_{\cX_*'}\le C \mathsf H^2 .
\end{equation}
Indeed, the connection difference is
$C^i{}_{jk}=h^{il}(D_j \hat h_{kl}+D_k \hat h_{jl}-D_l \hat h_{jk})/2$.
Use $\Ric(h)_{ij}=\gamma_{ij}+D_l C^l{}_{ij}-D_j C^l{}_{il}+C^l{}_{lm} C^m{}_{ij}-C^l{}_{jm} C^m{}_{il}$ and contract with $h^{ij}/2$. Integrate each differentiated connection once by parts. Coefficient differences cost $O(\mathsf H)$ in $\cX_*$, and a product of two first derivatives is in $L^{p_*/2}\subset \cX_*'$. The remaining linear term $-(\Delta_\gamma+1)\tr_\gamma \hat h/2$ is $O(\mathsf H^2)$ in $\cX_*'$ by the determinant condition. The fixed volume form gives $\|\dv_h w\|_{\cX_*'}\le C\mathsf W$. The scalar integrating factor for \eqref{eq:lum3} and its inverse are bounded in $\cX_*$. Thus
\[
 \|z(r)\|_{\cX_*'}\le C\left(1+\int_{r_0}^r(\mathsf H+\mathsf W)\,\dd t\right)=o(\sqrt r).
\]
The last step uses the small $L^2$ tail.

The Hessian of any component $\varphi$ of $\mathbf l$ is pure trace, so
$|\av{\varphi(K_h-1)}|\le C \mathsf H^2$. Pair \eqref{eq:lum2} with the round gradient of $\varphi$. The pairing of $\dv_h S$ is $O(\mathsf H\mathsf G)$ because its leading term $\tfrac12\dv_\gamma \hat h'$ pairs through $D^2\varphi$, and differentiating the determinant gives $\|\tr_\gamma \hat h'\|_{\cX_*}\le C \mathsf H\mathsf G$. The error in this leading replacement is $O(\mathsf H\mathsf G)$ in $L^2$ by the connection formula. Consequently $v_\varphi=\av{w\cdot_\gamma\dd\varphi}$ satisfies
\[
 \int|v_\varphi|\,\dd r\le C+C\int r(\mathsf H\mathsf G+\|\kappa\|_{\cX_*}+\|J_m\|_2)\,\dd r<\infty,
 \qquad r v_\varphi\longrightarrow0 .
\]
For the integral, interchange the order in $r^{-2}\int_{r_0}^r t^2(\cdots)\,\dd t$. For the limit use dominated convergence with the factor $t/r$ on $t\le r$. Replacing the round contraction by that for $h$ costs $O(\mathsf H\mathsf W)$, integrable with $r\mathsf H\mathsf W\to0$. Thus every term of the projected \eqref{eq:lum3}, including $\av{\varphi\kappa z}$, is integrable. The first limit in \eqref{eq:limit} exists.

Lemma~\ref{lem:unif} with $(\mathcal Y_0,\mathcal Y_1)=(\cX_*,W^{2,p_*})$ gives, for large $r$, $h=\rho_h^2 F^*\gamma$ with $\rho_h=e^{\lambda_h}$, $F=\exp X_h$ and
$\|\rho_h-1\|_{\cX_*}+\|F-\mathrm{id}\|_{W^{2,p_*}}\le C \mathsf H$.
Since $Z=w$ on these sections, \eqref{eq:mass} reads
\[
 2\bP_\tau(S_r)=\av{\rho_h(\mathbf l\circ F)
   [z+r(K_h-1+\dv_h w+\tau|w|_h^2)]}.
\]
Replacing the weight by $\mathbf l$ costs at most
$C \mathsf H[\|z\|_{\cX_*'}+r(\mathsf H+\mathsf W+\mathsf W^2)]=o(1)$.
The projected corrections then tend to zero by the bounds just proved. This gives the second limit, and applying Theorem~\ref{thm:finite} with $\tau=1/3$ proves the inequality.

\paragraph{Identification in a Bondi frame.}
Take the actual sheet to be $u_B=0$ in a collar with metric
\begin{equation}\label{eq:bondi}
 -Q(\mathcal V/r)\,\dd u_B^2-2Q\,\dd u_B\,\dd r+
 q_{AB}(\dd x^A-\mathcal U^A\dd u_B)(\dd x^B-\mathcal U^B\dd u_B).
\end{equation}
Assume $Q\to1$ and $\mathcal U\to0$ in $L^1(\sph)$ in this inertial frame, with the luminosity determinant condition also on adjacent sheets. Then
\[
 n=Q^{-1}\big(\partial_{u_B}+\mathcal U-\mathcal V\partial_r/(2r)\big),\quad
 \frac{Q'}Q=\kappa,\quad
 q\mathcal U'=2Qw-\dd Q,\quad
 Qp=\dv_\gamma\mathcal U-\mathcal V/r^2 .
\]
The last identity uses the vanishing $u_B$-derivative of the luminosity area element at fixed $r$. In particular
\[
 r-\mathcal V=z+(1-Q)(r-z)-r^2\dv_\gamma\mathcal U .
\]
The $\cX_*$ norm of $Q-1$ is integrable and $o(1/r)$ by the bound on $r\kappa$. By the estimate for $v_\varphi$ and the integrable $\mathsf H\mathsf W$ error, $r^2\av{\mathcal U'\cdot\dd\varphi}$ is integrable as well. Hence $r^2\av{\mathcal U\cdot\dd\varphi}\to0$ by integration from infinity. The charge in \eqref{eq:limit} therefore gives the four limiting moments of $(r-\mathcal V)/2$.
\end{proof}

An example distinguishes the four limits from convergence of an angular density. For $1/2<\delta<1$ put
$h=\gamma\exp(r^{-\delta}\gamma^{-1}H)$,
where $H$ is the trace-free Hessian of a nonzero degree-two harmonic $Y$. Set $j=e=J_m=0$ and solve \eqref{eq:lum1}--\eqref{eq:lum3} from a finite positive section with $p=0$. The leading terms give
\[
 r^\delta w\longrightarrow\frac{\delta}{2(2-\delta)}\dv_\gamma H,\qquad
 r^{\delta-1}z\longrightarrow-\frac{D^A D^B H_{AB}}{2-\delta}.
\]
In fact the leading term of $-\dv_h S$ is $\delta r^{-1-\delta}\dv_\gamma H/2$. In $z'$ the leading terms sum to $(\delta-1) r^{-\delta}D^A D^B H_{AB}/(2-\delta)$, with integrable errors. Here $D^A D^B H_{AB}=\Delta_\gamma(\Delta_\gamma+2)Y/2=12Y$. The density $z$ of the first limit diverges although \eqref{eq:integrable} holds. In the density of \eqref{eq:mass} the leading divergence cancels against $r(K_h-1+\dv_h w)$. We use \eqref{eq:integrable} in the given luminosity foliation only. The boost of a finite four-vector requires no control of radial derivatives of the matter in a different foliation.

\subsection{The same cut in a rest frame}

For the equality problem assume a smooth end. More precisely, on luminosity sections suppose
\begin{equation}\label{eq:smoothend}
 \begin{split}
 h&=\gamma+H/r+O(r^{-2}),\quad \tr_\gamma H=0,\qquad j,e=O(r^{-4}),\\
 w&=(\dv_\gamma H)/(2r)+o(r^{-1}),\qquad
 p=-1/r+2m_*/r^2+o(r^{-2}).
 \end{split}
\end{equation}
For this equality statement require the displayed remainder bounds after any finite sequence of angular covariant derivatives and $r\partial_r$. These bounds are preserved on graphs $r=t/\Phi(x)$ with $\Phi$ smooth and positive. Indeed differentiation there replaces $D_A$ by $D_A-(D_A\log\Phi)r\partial_r$ on the original components, while $t\partial_t=r\partial_r$. The integral hypothesis for the inequality is unchanged. For example in \eqref{eq:bondi} take
$Q=1+O(r^{-2})$, $\mathcal U=-(\dv_\gamma H)^\sharp/(2r^2)+o(r^{-2})$,
$\mathcal V=r-2m+o(1)$ with differentiated orders. Then
$m_*=m-D^A D^B H_{AB}/4$.
This expression has the same four moments as $m$.

A constant boost of each finite uniformization suffices for the inequality. To study equality using the complete rays we also compare the luminosity sections of the boosted sky. Let $\widetilde\gamma=\Phi^{-2}\gamma$ as in Section~1, so that $\widetilde r=\Phi r$. Its sections are graphs $r=\upsilon=t/\Phi$ on the original sheet. For a general graph $r=\upsilon(x)$ write $\lambda_\upsilon=\log \upsilon$, $h_\upsilon=h(\upsilon(x),x)$. Before boosting the generator, the graph expansion is
\begin{equation}\label{eq:graphlum}
 p_\upsilon=p|_\upsilon+\frac{\Delta_{h_\upsilon}\lambda_\upsilon}\upsilon+
       \frac{2w|_\upsilon\cdot_{h_\upsilon}\dd\lambda_\upsilon}\upsilon+\kappa|_\upsilon|\dd\lambda_\upsilon|_{h_\upsilon}^2 .
\end{equation}
This is \eqref{eq:graph} with an extra $\kappa|\dd \upsilon|_q^2$ from nonaffinity and the conformal transformation of the graph Laplacian. For $\upsilon=t/\Phi$, expand the Laplacian using the common area form of $h_\upsilon$ and $\gamma$. The derivative of $H$ cancels against $w$, giving
\[
 p_\upsilon=\frac{-1+\Delta_\gamma\lambda_\upsilon}{\upsilon}+
     \frac{2m_*+H:(\dd\lambda_\upsilon\otimes\dd\lambda_\upsilon-D^2\lambda_\upsilon)}{\upsilon^2}
                +o(\upsilon^{-2}) .
\]
The contraction is zero because $D^2\Phi$ is pure trace. Also $1+\Delta_\gamma\log\Phi=\Phi^{-2}$ by the two round curvatures. Since $\widetilde\ell=\ell/\Phi$, $\widetilde p=\Phi p_\upsilon$ yields $\widetilde m_*=\Phi^3 m_*$. The measure changes by $\Phi^{-2}$ and $\widetilde{\mathbf l}=A\mathbf l/\Phi$, proving the required covariance on the \emph{same} cut. In particular one must transform the equation of the boundary cut as well as the angular coordinates in a radiating spacetime.

In these labels $\widetilde H=\Phi^{-1}H$ and
$\widetilde w=w+\kappa\dd \upsilon-B^*\dd \upsilon-\dd\log\Phi=O(t^{-1})$
on the boosted levels. The matter bounds persist since $|\dd \upsilon|_q$ stays bounded and \eqref{eq:cone} controls the mixed component. Take this sky to be the rest sky and drop tildes. An affine parameter normalized at infinity has
$\dd s/\dd r=\exp(-\int_r^\infty\kappa\,\dd r)=1+O(r^{-2})$ with $s=0$ at the first cut, whence $r=s+u+O(s^{-1})$. The smooth end gives \eqref{eq:optend} and \eqref{eq:graphlum} on the almost constant graphs $r(s,x)$ gives
\[
 r^2p_{\rm aff}=-s-u+\Delta_\gamma u+2m_*+o(1).
\]
The rescaling of the transverse normal contributes $o(1)$ here. Integrate \eqref{eq:cross} on whole affine levels, using Gauss--Bonnet and the divergence theorem. Then
\[
 \frac{\dd}{\dd s}\av{r^2 p_{\rm aff}+s}
                =\av{|w_{\rm aff}|_h^2+r^2 e_{\rm aff}} .
\]
It follows that $\En_*$ in \eqref{eq:flat} is the rest energy. In the rest sky the complete sheet is therefore a datum of class $\Dc$ with $T\equiv\infty$ and $p_0=p_{\rm aff}|_{S_0}\ge0$.

\subsection{Equality at null infinity}

\begin{theorem}\label{thm:equal}
Under \eqref{eq:smoothend}, equality in \eqref{eq:limit} holds precisely for the constrained fields of a regular expanding Schwarzschild null sheet in the following sense. In a rest sky it runs from a cross section of the horizon of radius $\rad$ to a smooth cut $U=\psi(x)$ of null infinity, along rays of unit Killing energy with subcritical impact $|\dd\psi|<3\sqrt3\,\rad/2$. The induced metric, null expansion, normal connection and transverse trace agree with those on this sheet, and $\T(\ell,\cdot)=0$.
\end{theorem}

\begin{proof}
In the rest sky, the equality case of Theorem~\ref{thm:abstract} gives $a=\rad$, $p_0=0$, $\cw=\cw_*$, $j=e=0$, $J_m=0$, $M=0$ and $\mJ E=0$. Unlike the finite case, there is now no prescribed shear-free interval. By \eqref{eq:moment},
\begin{equation}\label{eq:intercept}
                A_\infty=c\Id-\nabla b .
\end{equation}
Its symmetry gives $\dd b=0$, so $b=\dd\psi$ globally.

Use coordinates $(U,R,\Omega)$ in the Schwarzschild metric
\[
             -f\,\dd U^2-2\,\dd U\,\dd R+R^2\gamma,\qquad f=1-a/R .
\]
For $x\in\sph$ take the unit Killing energy ray ending at $(U,\Omega)=(\psi(x),x)$ at infinity, with angular momentum $b^\sharp(x)$. Its equations with the same affine parameter are
\[
 R'=D,\qquad U'=\frac{d^2}{R^2(1+D)},\qquad
 \Omega'=\frac{b^\sharp_{\parallel}}{R^2},
\]
where the subscript denotes parallel transport on the round great circle. These equations follow from the conserved energy $R'+fU'=1$, the angular geodesic equation and nullity. The pairing of the tangent with a connecting Jacobi field is constant. Its limit is $-\dd\psi+b=0$, so these rays are orthogonal to their connecting fields wherever regular.

At fixed $R$ the angle is obtained by following the great circle backwards through
\[
 I=d\int_R^\infty\frac{\dd y}{y^2\sqrt{1-(1-a/y)d^2/y^2}},
 \qquad I_d\big|_R=\int_s^\infty\frac{\dd t}{g(t)^2}.
\]
The angular derivative in the transported frame has rows $e^1-I_d H_1$ and $\cos I\, e^2-(\sin I/d)H_2$. Indeed the longitudinal derivative changes the angle by $I_d\dd d$, while the transverse derivative solves the unit-sphere Jacobi equation with initial direction derivative $-H_2/d$. Orthogonality at fixed $R$ gives $\dd_x U=b_{\parallel}\cdot\dd_x\Omega$. The metric of the two connecting fields therefore multiplies the lengths in the two angular directions by $RD$ and $R$ respectively. Changing back to fixed $s$ adds multiples of the null generator and preserves their pairings. Thus a coframe for this metric has rows
\begin{equation}\label{eq:Schrows}
 F_1=g(e^1-I_d H_1),\qquad
 F_2=R(\cos I\, e^2-(\sin I/d)H_2),
\end{equation}
using the continuous limit at $d=0$.

By $I'=-d/R^2$, $(I_d)'=-1/g^2$ and \eqref{eq:ray}, these rows solve $F_1''=\lambda F_1$ and $F_2''=-\lambda F_2$, that is $\mJ F=0$ in the transported basis with $b=d\,e^1$, and have asymptote $(s+c)\Id-H+O(s^{-1})$. Consequently $E=F$ by \eqref{eq:intercept}. Indeed a difference $y$ satisfying $y''=\pm\lambda y$ with zero limiting value and slope satisfies
$|y(s)|\le\int_s^\infty(t-s)\lambda(t)|y(t)|\,\dd t$.
The integral operator contracts in supremum norm on a sufficiently distant tail. Uniqueness then gives equality everywhere. In particular $\det F>0$. The angular map at each $R$ is a local diffeomorphism by \eqref{eq:Schrows}, of degree one by continuation from infinity. Thus the Schwarzschild sheet is globally regular and the horizon cut has area $4\pi a^2$.

It remains to identify the connection. For the Killing field $\xi=\partial_U$ put $\Pi=-g_{\rm spacetime}(\xi,\dd_x)=f\dd_x U+\dd_x R$ on the affine levels. It vanishes at $R=a$ and
\[
 \Pi'=f_R(D\,\dd_x U-U'\dd_x R)=E^*X .
\]
Indeed $D\,\dd U-U'\dd R$ annihilates the ray so may be evaluated on the connecting fields at fixed $R$, where it equals $D d(e^1-I_d H_1)=d F_1/R$. Thus $\Pi=Y$ from \eqref{eq:comparison}. The Killing equation and $\xi\cdot\ell=-1$ give $\Pi'=2w+2B^*\Pi$ on this Schwarzschild sheet. This is precisely the condition $\cw=\cw_*$ on the actual sheet. Finally $\partial_U$ is the transverse normal on the horizon, so $p_0=0$ there. The remaining expansion agrees by \eqref{eq:cross}.

Conversely the rows \eqref{eq:Schrows} of such a regular Schwarzschild sheet give its parallel coframe. Indeed $F^*F'-F'^*F$ is constant by the row equations and vanishes at infinity by symmetry of $H$. The asymptote gives $\av c=\av u$, and \eqref{eq:moment} gives $M=0$. With the connection just computed all squares vanish. The energy is $a/2$, which saturates \eqref{eq:limit}. Small nonconstant smooth $\psi$ give examples. The angle map is then $C^1$ close to the identity uniformly up to both ends by the quadratures in $1/R$, and expansion follows from focusing and unit final slope.
\end{proof}
\section{The charge at a constant boundary time}\label{sec:ads}

Let $\nu=1/L_{\rm AdS}^2>0$ with $L_{\rm AdS}$ the cosmological length. Assume that the expanding hypersurface runs from $S_0$ to an entire constant-time cut $t=t_0$ of a smooth timelike conformal boundary. Require smooth transverse arrival with a diffeomorphism of the generator labels onto the cut. We take a vacuum collar with a smooth differentiated Fefferman--Graham expansion, in dimensionless $z,t$,
\begin{equation}\label{eq:fg}
 \begin{split}
 g&=\frac{L_{\rm AdS}^2}{z^2}(\dd z^2+g_z),\\
 g_z&=-(1+z^2/4)^2\dd t^2+(1-z^2/4)^2\gamma+z^3 H+O(z^4),
 \qquad \tr_\gamma H_{AB}=H_{tt}.
 \end{split}
\end{equation}
The clock measures physical time $L_{\rm AdS}t$. In the following limit the uniformizations are aligned to the boundary sphere.

\begin{theorem}\label{thm:ads}
Under these hypotheses and the initial, expansion and matter assumptions of Theorem~\ref{thm:finite}, for every fixed $\tau$ the limiting charge is
\begin{equation}\label{eq:boundary}
 \lim_{z\downarrow0}\bP_\tau(S_z)
      =\frac{3L_{\rm AdS}}{16\pi}\int_{\sph}(1,\bn)\,H_{tt}(t_0,\cdot)\,\dd\Omega_\gamma .
\end{equation}
Its rest mass is at least $m_\nu(\rad)$ for every $\rad>0$. Equality has the rigidity of \eqref{eq:radial} on the entire sheet in the limiting rest frame.
\end{theorem}

\begin{proof}
Near the wall let $t=\varphi_t(z,x)$ on the sheet. The null equation
\[
 (\partial_z\varphi_t)^2+g_z^{tt}-2g_z^{tA}\partial_A\varphi_t+g_z^{AB}\partial_A\varphi_t\, \partial_B\varphi_t=0
\]
gives $\varphi_t=t_0\pm(z-z^3/12)+O(z^4)$. Thus $\partial_A\varphi_t=O(z^4)$ and the angular velocity along a generator per unit $z$ is $O(z^3)$. The change of angle to the boundary is $O(z^4)$.

On the cut $S_z$ take the outward unit normal $N_z=-z\partial_z/L_{\rm AdS}$ and the timelike unit normal $U$ within the timelike $z$-cylinder, of the orientation of the expanding generator. Use $\ell=U+N_z$, $n=(U-N_z)/2$. The traces along $N_z,U$ satisfy
\[
 H_{N}=L_{\rm AdS}^{-1}\big(2+z^2-\tfrac32z^3H_{tt}+O(z^4)\big),\qquad
 H_U=O(z^3/L_{\rm AdS}),\qquad \theta p/2=(H_U^2-H_N^2)/4 .
\]
Indeed $H_N$ is $2/L_{\rm AdS}$ minus $z/(2L_{\rm AdS})$ times the trace of $\partial_zg_z$ on the graph with its tangent vectors held fixed. This trace is $-2z+3z^2 H_{tt}+O(z^3)$. The angular shift and compact time derivative of the angular metric are $O(z^3)$, and the graph tilt is $O(z^4)$. Also $w_A=-g(U,\nabla_{E_A}N_z)=\tfrac12(\partial_z g_z)(L_{\rm AdS}U/z,E_A)$ with $E_A=\partial_A+(\partial_A\varphi_t)\partial_t$, so $w_A=O(z^2)$. Since $\dd\log\theta=O(z^3)$ in angular components,
\[
 K_q=\frac{z^2}{L_{\rm AdS}^2}+O\Big(\frac{z^4}{L_{\rm AdS}^2}\Big),\qquad
 \dv_q Z=O\Big(\frac{z^4}{L_{\rm AdS}^2}\Big),\qquad
 F_\tau+\frac1{L_{\rm AdS}^2}=\frac{3z^3}{2L_{\rm AdS}^2}H_{tt}+O\Big(\frac{z^4}{L_{\rm AdS}^2}\Big).
\]
After dividing out $L_{\rm AdS}^2(1-z^2/4)^2/z^2$ the angular metric is $\gamma+O(z^3)$ in every $C^{k,\alpha}$. Lemma~\ref{lem:unif} at each fixed H\"older regularity gives an aligned uniformizing map $\exp X_h=\mathrm{id}+O(z^3)$ and conformal factor $e^{\lambda_h}=1+O(z^3)$, so that $\tR=L_{\rm AdS}(1-z^2/4+O(z^3))/z$. Equation \eqref{eq:boundary} follows.

Apply Theorem~\ref{thm:finite} with $\tau=1/3$ and pass to the limit. The resulting four-vector is timelike. Apply its rest boost to all finite skies. Use fixed generator labels and let $v^2=\dd A_q/\dd\Omega$ in the limiting rest sky, as a function of any fixed affine parameter $\tilde s$ starting at $S_0$. Write $\varkappa_z=(\dd\Omega/\dd\Omega_z)^{1/2}$ for the change to the sky of the finite cut at $\tilde s_z(x)$. Then $\varkappa_z\to1$ smoothly. Its normalized affine parameter is $s=\varkappa_z v'(\tilde s_z)\tilde s$, with primes here denoting $\tilde s$-derivatives. The endpoints $\tilde s_z$ tend uniformly to infinity. Indeed the affine parameter derivative with respect to a transverse compact affine parameter grows as a positive smooth factor times $z^{-2}$. Thus
\[
 u_z-r_{i,z}=\varkappa_z\big(v(\tilde s_z)-\tilde s_z v'(\tilde s_z)-v(0)\big)
             =\varkappa_z\int_0^{\tilde s_z}\tilde s\,(-v'')\,\dd\tilde s .
\]
At equality \eqref{eq:balance} and \eqref{eq:squares} give $\av{u_z^3}_z\to\rad^3$, where the average uses the finite sky. Since $u_z\ge r_{i,z}=\varkappa_zv(0)$, the power mean inequality forces $v(0)=\rad$ and the mean difference of the cubes tends to zero. By the displayed formula and $v''\le0$, $v''=0$ on every compact interval. Thus there is no shear, $j=0$ and $u_z=r_{i,z}$. The affine scalings tend smoothly to $v'(0)>0$. In \eqref{eq:flat} the mean of $u_z$ tends to $\rad$, so the remaining nonnegative terms vanish on every fixed compact subinterval in the limiting scaling. The normalized metric is constant along the rays and tends to the limiting round sky. Equation \eqref{eq:cross} gives \eqref{eq:radial}. The converse follows by the finite equality result.
\end{proof}

The normalization in \eqref{eq:boundary} gives the energy and conformal dipole of the holographic stress tensor with physical time $L_{\rm AdS}t$ \cite[eq.~(3.18)]{dhs}. For the shear-free Robinson--Trautman family a Schwarzschild--anti-de Sitter area bound was obtained by Bakas and Skenderis \cite[eqs.~(3.36)--(3.45)]{bs}. The proof here allows shear throughout the interior. The transverse arrival at a constant boundary time in \eqref{eq:fg} is used in identifying the charge.

\section{Electric and magnetic charge}\label{sec:charge}

A finite observation can distinguish two distributions of the same total charge. The term to add to the energy is quadratic in the local flux densities. In proving the bound we shall also need the current that transfers flux between the generators.

Let $\mF$ be a source-free Maxwell two-form. Assume that the tensor remaining after subtracting
\[
 \T^{\rm M}_{ij}=2\left(\mF_{ik}\mF_j{}^k
                       -\tfrac14 g_{ij}\mF_{kl}\mF^{kl}\right)
\]
from $\T$ satisfies the same one-direction condition as in Theorem~\ref{thm:finite}. Use the subscript $N$ for this remaining matter. On any section set
\[
 P=\mF(\ell,n),\qquad \mF|_{TS}=B_{\rm M}\,\dd A_q,\qquad
 t=\mF(\ell,\cdot)|_{TS},\qquad
 Q=\frac1{4\pi}\left|\int_S(P+i B_{\rm M})\,\dd A_q\right|.
\]
Both real fluxes in the integral are conserved. By a constant duality rotation take the complex integral to be $4\pi Q$. At the observing section put
\begin{equation}\label{eq:chobs}
 (\En_{\rm ch},\bD_{\rm ch})
 =\tfrac12\av{(1,\bn)\tR^3(F_{1/3}+\nu+P^2+B_{\rm M}^2)} .
\end{equation}
Both added scalars are unchanged by reciprocal rescaling of the two null normals. Thus the transformation law is still that of \eqref{eq:mass}.

\begin{theorem}\label{thm:charge}
Under these matter assumptions and the geometric hypotheses of Theorem~\ref{thm:finite}, let $a_e\ge0$ be determined by $a_e^2+3\nu a_e^4=Q^2$. Set $b_*=\max(\rad,a_e)$. Then
\begin{equation}\label{eq:chineq}
 \begin{split}
 \En_{\rm ch}&\ge\sqrt{|\bD_{\rm ch}|^2+m_{\nu,Q}(\rad)^2},\\
 2m_{\nu,Q}(\rad)&=\min_{b\ge\rad}(b+\nu b^3+Q^2/b)
                =b_*+\nu b_*^3+Q^2/b_* .
 \end{split}
\end{equation}
This is the sharp infimum for all initial areas and charges. Equality at finite distance requires $\rad\ge a_e$. It holds precisely for radial Reissner--Nordstr\"om data with the indicated cosmological constant, in a rest sky and up to the duality rotation. Retain $r,q,\theta,w$ of \eqref{eq:radial} and allow any terminal graph. The remaining constrained fields are
\[
 t=0,\quad B_{\rm M}=0,\quad P=Q/r^2,\quad \T_N(\ell,\cdot)=0,\qquad
 p=-\frac1r\left(1-\frac{2m_{\nu,Q}(\rad)}r+\frac{Q^2}{r^2}+\nu r^2\right).
\]
This specifies no value of $\mF(n,\cdot)|_{TS}$.
At $\nu=0$ the bound holds also for $(E_B,\mathbf D_B)$ under \eqref{eq:integrable} and the other hypotheses of Theorem~\ref{thm:bondi}. At such an end with the stronger hypothesis \eqref{eq:smoothend}, equality holds precisely for the constrained fields on the regular subcritical Reissner--Nordstr\"om sheets described below. For $\nu>0$ the same bound holds for the boundary charge \eqref{eq:boundary} if the vacuum collar is replaced by the differentiated expansion \eqref{eq:fg} and a Maxwell field smooth in the conformal compactification. Equality there has the finite radial rigidity.
\end{theorem}

\begin{proof}
We first determine how the fluxes change between sections.
In affine sections put $\epsilon=E^{-*}t$, $t_\perp=E^*J\epsilon=*_q t$, with $J$ as in Section~\ref{sec:coframe}. Direct contraction gives
\begin{align}
 j_{\rm M}&=|\epsilon|^2,\qquad J_{\rm M}=2(Pt-B_{\rm M}t_\perp),
 \qquad e_{\rm M}=P^2+B_{\rm M}^2,\notag\\
 e_{\rm M}-J_{\rm M}(V)+j_{\rm M}|V|_q^2
 &=(P-t(V))^2+(B_{\rm M}+t_\perp(V))^2 .\label{eq:chsquare}
\end{align}
In particular the components $\mF(n,\cdot)|_{TS}$ cancel. The two intrinsic Maxwell equations are
\begin{equation}\label{eq:chgauss}
 (r^2P)'=\dv_\gamma(h^{-1}t)=*_\gamma\dd t_\perp,\qquad
 (r^2 B_{\rm M})'=*_\gamma\dd t .
\end{equation}
Indeed the closed two-forms on the cylinder are $r^2P\,\dd\Omega_\gamma+\dd s\wedge t_\perp$ and $r^2 B_{\rm M}\,\dd\Omega_\gamma+\dd s\wedge t$, the restrictions of the dual and the original field with compatible signs. Only these two equations are needed.

For the end \eqref{eq:tail} put $t=0$, with $r^2(P+i B_{\rm M})$ constant along each ray at its value on the graph. With $k_T=\dd T$ the graph scalars are $P_g=P+t(k_T^\sharp)$ and $B_{{\rm M},g}=B_{\rm M}-t_\perp(k_T^\sharp)$. Thus the two pullbacks agree across the join. This gives \eqref{eq:chgauss} weakly even if the current jumps. For example, with outer minus inner traces, $[r^2P]=-*_\gamma(\dd T\wedge[t_\perp])$. This is exactly the atom from the angular derivative on the right of the electric equation. Retain zero remaining matter there. The extra integral of $r^2 e$ beyond $T$ is $\tR^3(P_g^2+B_{{\rm M},g}^2)$. Consequently Lemma~\ref{lem:balance} applies to \eqref{eq:chobs}, with $\En_*$ now given by \eqref{eq:flat} including that integral.

\paragraph{Fixing the electric potential.}
Fix $0\le\vartheta_*\le1$. Let the fitted length $a$ determine the comparison charge $q_*=\vartheta_* a$. In \eqref{eq:ray}--\eqref{eq:kernels} take
\begin{align}
 a_Q&=a+q_*^2/a,\quad f=1-a_Q/R+q_*^2/R^2,\quad k_a=f_R/R,\notag\\
 \lambda&=-d^2 k_a'/(2g)=\frac{3a_Qd^2}{2R^5}-\frac{4q_*^2d^2}{R^6},
 \qquad q_0=\frac{q_*}{R^2},\quad C_0=\frac{q_* d}{R^3} ,\label{eq:chrays}
\end{align}
with $K_a=k_a-d^2k_a'l$, and in \eqref{eq:kernelmatrix} $\mK=K_a\Id+k_a'l\,\bbs$ and $\Lb=\bigl(3a_Q/(2R^5)-4q_*^2/R^6\bigr)(d^2\Id-2\,\bbs)$, still polynomial in the components of $b$ with scalar coefficients smooth in $d^2$. Use $d_c^{-2}=\max_{R\ge a} f/R^2$. Equations \eqref{eq:id1}, \eqref{eq:delay}, \eqref{eq:impactder} persist, while \eqref{eq:id2} becomes
\begin{equation}\label{eq:chU}
 U=f''/2+3d^2k_a^2/4=f\lambda-k_ag'+q_0^2
\end{equation}
by $f_{RR}/2+f_R/R=q_0^2$. Keep the first definition of $\mA$ in \eqref{eq:A}, so the second expression uses $U-q_0^2$ in place of $U$.

There is one further change. The operator and moment of \eqref{eq:J}--\eqref{eq:M} acquire the current insertion
\begin{equation}\label{eq:chrow}
 \Xi=\frac{2q_*}{R^3}\,(Jb^\sharp)\otimes t_\perp,\qquad
 \mJ E=E''+\Lb E+\Xi,\qquad
 \mT=\int_0^\infty(\mK E+gl\,\Xi)\,\dd s .
\end{equation}
The insertion $\Xi$ is linear in $Jb^\sharp$ with scalar coefficient smooth in $d^2$, so it vanishes at $b=0$. In an oriented basis at a sky point with $b=d\,e^1$, write $x=E_1,y=E_2$ and $\epsilon=\epsilon_1+i\epsilon_2$; then $\Xi$ has first row zero and second row $\Xi_2=2C_0 t_\perp=2C_0(\epsilon_1 y-\epsilon_2 x)$. This uses the measured current even if $Q=q_*$. Take $A_0,B_0$ to be the two complex components of the changed $\mJ E$. The definitions of $v,z,M,\widehat v,Y_0$ are unchanged.

\paragraph{The polynomial.}
In \eqref{eq:first} the subtraction on the left becomes $(1-\vartheta_*^2)(a^2+\rad^2)/(2a)$. The counterterm in \eqref{eq:polynomial} becomes $S+2u-a_Q-a$. Indeed the boundary flux of the focusing equation is now $-(1-\vartheta_*^2)r_i^2/(2a)$ at zero and $S+u-3a_Q/2+o(1)$ at the upper limit. All other terms in \eqref{eq:first} retain their form.

Work in the basis of the previous paragraph at each sky point, as in the proof of Proposition~\ref{prop:green}. Write $C_x=(\mT_1-e^1)/L$ and use the first-row primitive $V_x=fx-gI_x+C_xgl$ of \eqref{eq:primitive}, with $I_x=\int_0^sk_ax$. Put
\[
 \mathcal R_1=-V_x+M_1H_0=-fx+g(I_x+l H_1).
\]
The two new bulk terms to add to the right side of \eqref{eq:greenresult} are
\begin{equation}\label{eq:chbulk}
        \int_0^\infty (q_0^2r^2+\mathcal R_1\wedge\Xi_2)\,\dd s .
\end{equation}
To verify this, \eqref{eq:primitive} is unchanged and \eqref{eq:P} gives
\[
 D_2V_x=(fx')'+(U-q_0^2)x+d^2 k_a'I_x+C_x K_a .
\]
The row boundary bracket is $-S-2u+a_Q+c+C_x\wedge e^2+o(1)$ since $g\int_s^\infty k_ax\,\dd t\to a_Q e^1$. Thus the calculation with the old second row adds just $q_0^2 x\wedge y$ to the integrand. Rewriting the pairing with the new second source costs $-V_x\wedge\Xi_2$, while rewriting the subtracted determinant using the new $M$ adds $M_1\wedge H_0\Xi_2$. This proves \eqref{eq:chbulk}. The divergence in Proposition~\ref{prop:green} is still a divergence because $\partial_d c=-dL$.

\paragraph{Cancellation with the work of charge transport.}
Test the electric equation in \eqref{eq:chgauss} with $\varphi=-q_*/R$. It is $-\vartheta_*$ initially and tends to zero. This gives
\begin{equation}\label{eq:chwork}
 2\vartheta_* Q=2\av{\int_0^\infty
             (r^2\varphi' P-\dd_x\varphi\cdot_h t)\,\dd s},
 \qquad \varphi'=q_0D .
\end{equation}
For an actual infinite end satisfying \eqref{eq:optend}, one can take the upper boundary along a sequence with $\av{r^2P^2}\to0$, since $r\varphi$ is bounded. Also $|t|_\gamma=O((1+s)^{-1})$ by $j_{\rm M}\le j=O(s^{-4})$. The two bulk terms converge absolutely.

Subtract \eqref{eq:chwork}. Completing the first square in \eqref{eq:chsquare} replaces $P-t(V)$ by $P-t(V)-q_0D$. To combine the remaining cross term with the current insertion use
\[
 \dd_x\varphi-\varphi'Y=-C_0 g(I_x+lH_1)=-C_0(fx+\mathcal R_1),
 \qquad
 \mathcal R_1\wedge\Xi_2=2C_0 r^2\,\mathcal R_1 E^{-1}\epsilon .
\]
The first identity uses $R_d=-dDl$ and $Y=d I_x$. For the second use the two rows of $E$ in $\Xi_2$. Thus $2(\dd_x\varphi-\varphi'Y)\cdot_h t+\mathcal R_1\wedge\Xi_2=-2C_0fr^2\epsilon_1$. Together with $r^2q_0^2(1-D^2)=r^2 f C_0^2$ and $fr^2j$, this leaves
\begin{equation}\label{eq:chfocus}
                    fr^2(j_N+|\epsilon-C_0|^2).
\end{equation}

\paragraph{The complex square.}
Assume \eqref{eq:fit} for the new moment. The Wronskian \eqref{eq:moment} still holds, since the insertion on both sides is the same integral of $H_0\Xi$. Thus the far flux of $\widehat v/g$ is $H^++u-c$ as before, and its product with $\bar\zeta$ integrates to zero. In the basis above, $\Xi E^{-1}$ has first row zero and second row $(-2C_0\epsilon_2,2C_0\epsilon_1)$. Its complex-linear component is $C_0\bar\epsilon$. Accordingly \eqref{eq:slots} becomes
\[
         A_0=\bar\mu B_0-\varpi\alpha(j-C_0\bar\epsilon),
               \qquad \sigma=|\mu'|/\varpi .
\]
In \eqref{eq:crossG} replace $j$ by $j-C_0\bar\epsilon$ in the pairing only. The weight change in Section~\ref{sec:means} uses the full focusing density $j$. By \eqref{eq:chU}, the coefficient of $|Y_0|^2$ after this change is
\[
 \frac j f+\frac{3f_R^2}{4f^3}-\frac{q_0^2}{f^2}
 =\frac j f+\Theta,\qquad
 \Theta=\frac{3(a-q_*^2/a)^2}{4R^4 f^3}+\frac{2q_0^2}{f^2} .
\]
Here $f'^2+fd^2k_a^2=f_R^2$ and $R^4 f_R^2=(a-q_*^2/a)^2+4q_*^2f$. The boundary term \eqref{eq:far} is $(c-u+a_Q/2)|\zeta|^2$, with mean $a_Q|\zeta|^2/2$. At $\vartheta_*=1$ one has $f\asymp s^2$, $l=O(s^3)$ at zero. Integrating the Green flux in \eqref{eq:green} gives $\widehat v,z=O(s^3)$ with first derivatives $O(s^2)$. The lower boundary still vanishes and the squares are integrable.

Put $\pi_0=\widehat v/\alpha$. Since $|Y_0|^2=r^2|\pi_0|^2$, the $j$ term, the pairing and \eqref{eq:chfocus}, divided by $r^2$, give
\begin{align*}
 &\frac j f|\pi_0|^2+2\re\big(\overline{\pi_0}(j-C_0\bar\epsilon)\big)
                   +f(j_N+|\epsilon-C_0|^2)\\
 &\hspace{10mm}=\frac1f\left(j_N|f+\pi_0|^2+
                  |\pi_0\epsilon+f(\epsilon-C_0)|^2\right).
\end{align*}
This uses $j-C_0\bar\epsilon=j_N+(\epsilon-C_0)\bar\epsilon$. In particular the imaginary part of the new linear component is essential. Defining $\mathcal N=e_N-J_N(V)+j_N|V|_q^2$, we have proved
\begin{align}
 2\En_*-(1-\vartheta_*^2)\frac{a^2+\rad^2}{2a}-2\vartheta_* Q
 &=\tfrac {a_Q}2|\zeta|^2+
   \av{r_i^2p_0+\mQ(z-\mu\widehat v)+\frac{|M^-|^2}L
                    +\int_0^\infty \mathcal I\,\dd s},\label{eq:chidentity}\\
 \mathcal I&=|\cw-\cw_*|^2+r^2\mathcal N
        +r^2|\mathfrak D(Y_0/h_0)|^2+\Theta|Y_0|^2\notag\\
 &\quad+r^2\{(P-t(V)-q_0D)^2+(B_{\rm M}+t_\perp(V))^2\}\notag\\
 &\quad+\frac{r^2}f\{j_N|f+\pi_0|^2+
                  |\pi_0\epsilon+f(\epsilon-C_0)|^2\} .\notag
\end{align}

\paragraph{Existence of the fit.}
Use the homotopy of Section~\ref{sec:degree}, multiplying the current insertion in $\mT$ by the homotopy parameter. We detail the estimates to handle the extremal case and to avoid any decay assumption on angular derivatives of $t$.

At fixed $\vartheta_*$ the exterior maximum of $f/R^2$ is nondegenerate, at the larger root $R_{\rm ph}$ of $-2R^2+3a_QR-4q_*^2=0$. It lies in $[3a/2,2a]$, including $2a$ for $\vartheta_*=1$. Thus \eqref{eq:crit} holds with $s(5a/2)$ in place of $s(2a)$. In \eqref{eq:crit2} one can use $k_a+|K_a|$. Indeed $k_a\ge0$, $K_a=k_a+2\lambda gl$ and $g\,\dd s=R\,\dd R$, so the added term after division by $L$ is bounded in absolute value by $2|\lambda|R\,\dd R$. Its negative part is confined to $R<8q_*^2/(3a_Q)\le4a/3$ where $s=O(a)$. On $5a/2\le R\le3a$ near criticality, $l/L$ is bounded below, $s\gtrsim aN_c$ and $2\lambda R\,\dd R$ has mass bounded below. This gives \eqref{eq:crit3}.

The added moment divided by $L$ is
\[
  2(Jb^\sharp)\otimes\int_0^\infty W_Q\, t_\perp\,\dd s,\qquad
        W_Q=\frac{q_* D}{R^2}\frac lL .
\]
It and its direction derivative are bounded independently of $a,d$. In fact $s\ge R-a$, $|t_\perp|\lesssim(1+s)^{-1}$, and $l/L\lesssim\min(1,(R/a-1)^2)$ by the regular interval next to $a$. Hence
\[
 d\int_0^\infty W_Q |t_\perp|\,\dd s
 \lesssim q_*d\int_a^\infty\frac{\min(1,(R/a-1)^2)}{R^2(R-a)}\,\dd R
 \lesssim 1 .
\]
The estimates for $\av{N_c},P_*$ and $\zeta$ therefore persist. On a finite strip split at $T$ for smooth dependence on the sky and the subcritical parameters. On an infinite end first insert a smooth nonincreasing cutoff $\chi(s/s_\chi)$ in this added moment only, with $s_\chi\ge1$ tending to infinity and $\chi=1$ on $[0,1]$, zero on $[2,\infty)$. This gives smooth fixed points on the original finite strip and for each truncation of the smooth infinite end. We address the regularity at a translated break separately below.

In \eqref{eq:boch} the part of $d(\partial_{e_1}\Sigma_d-\partial_{e_2}\Sigma_c)$ from this moment is, apart from the homotopy factor,
\[
 -2d^2\int_0^\infty W_Q\chi\, *_\gamma\dd t_\perp\,\dd s
     =2d^2\int_0^\infty (W_Q\chi)' r^2 P\,\dd s .
\]
Indeed the added parts of $\Sigma_d,\Sigma_c$ are $-2d$ times the weighted integrals of $(t_\perp)_2,(t_\perp)_1$ respectively. Use \eqref{eq:chgauss} also at a moving join, where we take $\chi=1$. This derivative requires only the flux itself. For the infinite equality argument take \eqref{eq:smoothend}, which gives $r^2|P|\lesssim1$ also in the affine rest sky by the transformed matter bounds. The finite continuation has this estimate as well. The total variation of $W_Q\chi$ is $O(q_*/a^2)$ since $D$ decreases and then increases, $l/L$ increases from zero to one and $R^{-2}$ decreases from $a^{-2}$. Consequently at a positive maximum of $d$, \eqref{eq:boch} gives
\[
                d^2+\Sigma_d^2+\Sigma_c^2\lesssim 1+d^2/a .
\]
If $a\to\infty$ this bounds $d$, and the mean intercept equation gives the same contradiction as before. Now $d\lesssim a$ gives bounded $d$ and hence bounded $\Sigma_d$ at its maximum. As $\Delta_c\to0$, \eqref{eq:crit3} and bounded $\zeta$ would give $|\Sigma_d|\gtrsim a N_c$ there, a contradiction since $a\ge\bar u>0$. These bounds are uniform in the cutoff. The round homotopy origin has the same degree one by the argument of Lemma~\ref{lem:degree}: at $t=0$ the insertion is switched off, the data are constant on the sky, so that $\mathcal S\equiv0$ and $c=a$ at $b=0$, and the remaining kernels are even in $b$. This proves existence for each truncation. On a common compact subcritical parameter range the moments converge uniformly as $s_\chi\to\infty$. The inverse in \eqref{eq:map} gives compactness in $C^0$ and then convergence along a subsequence in $W^{1,p}$ for any fixed $p>2$. This suffices for all angular integrations above, by smooth approximation in $W^{1,p}$, since all kernels in \eqref{eq:kernelmatrix} and \eqref{eq:chrow} are polynomial in $b$ with coefficients smooth in $d^2$, and Section~\ref{sec:comparison} never differentiates a frame in $x$. No differentiated Maxwell end condition enters.

\paragraph{Restarting the comparison.}
In the present paragraph $U_2=\av{u^2}^{1/2}$ and $\mathcal W=|w|_h^2+r^2e$. We first work with the finite observation and appended fields. Formula \eqref{eq:chidentity} gives
\begin{equation}\label{eq:flatprice}
 2\En_*-\av{r_i^2p_0}\ \ge\ (1-\vartheta_*^2)\rad+2\vartheta_* Q
                   \qquad(0\le\vartheta_*\le1).
\end{equation}
At $Q\le\rad$ take $\vartheta_*=Q/\rad$ and add the volume term of Lemma~\ref{lem:balance}. This gives the energy bound in \eqref{eq:chineq}. At $Q>\rad$ even $\vartheta_*=1$ would give only $2Q+\nu\rad^3$ for twice the observed energy. When $\nu>0$ this loses part of the price of the electric field.

At $\vartheta_*=1$ the right side of \eqref{eq:flatprice} is independent of the initial area. Start the comparison at any later affine level $s=s_*\ge0$. More precisely, cancel the term $\av{r_i^2p_0}$ from the two sides of \eqref{eq:chidentity}. The remaining identity uses only the optical fields, the momentum equation, focusing and the Maxwell constraints. Translating $s$ by $s_*$ adds $s_*$ to $u$ and leaves the sky and the net charge fixed. The identity gives
\begin{equation}\label{eq:restart}
         \av{u+s_*+\int_{s_*}^\infty \mathcal W\,\dd s}\ \ge\ 2Q\qquad(s_*\ge0) .
\end{equation}
No sign, or even a choice, of transverse expansion is required at the new origin. If $s_*<\min T$ the translated data are again of class $\Dc$, and if $s_*\ge\max T$ they have no break.

When the level $s=s_*$ meets the break we smooth the shear across it. On the inner side the shape $h=q/r^2$ equals $\gamma$ at $s=T(x)$; let $\mathring B_-$ be the trace-free part of $B(T^-)$, symmetric for $\gamma$ there. Fix $\Psi\in C^\infty([0,1])$ with $\Psi(0)=0$, $\Psi'(0)=1$ and $\Psi=0$ near $1$. For small $\eps>0$ keep the inner fields and replace the appended fields by a layer on $T\le s\le T+\eps$ followed by a shear-free end. In the layer take
\begin{gather*}
 h=\gamma\exp\big(2\eps\,\Psi((s-T)/\eps)\,\mathring B_-\big),\qquad
 j_N=e_N=J_N=0,\\
 t=0,\qquad r^2(P+iB_{\rm M})=\tR^2(P_g+iB_{{\rm M},g})\text{ along rays},
\end{gather*}
and solve \eqref{eq:focus} and \eqref{eq:mom} from the inner values of $r,r',w$. Beyond $T+\eps$ continue with zero shear, zero non-Maxwell matter and the same Coulomb fluxes, so $t=0$ and $r^2(P+iB_{\rm M})$ remains constant on each ray. The shear $\Psi'\mathring B_-$ is continuous at the break and vanishes near $T+\eps$. Thus $[B]=0$, the normalized coframe is jointly $C^{1,1}$ and $\mJ E$ has no atom.

Put $\tau=(s-T)/\eps$. At fixed $\tau$ the focusing equation gives $r=\tR+O(\eps)$ and $r'=1+O(\eps)$ with all angular derivatives, by smooth dependence on parameters on the fixed interval $[0,1]$. At fixed $s$ the first angular derivatives of $r,r'$ and $h$ are still bounded since their $\tau$ derivatives are $O(\eps)$. Differentiating the shear in \eqref{eq:mom} now gives
\[
 (r^2w)'=\eps^{-1}r^2\Psi''(\tau)\mathring B_-^*\dd T+O(1),\qquad
 w(T+\eps\tau)=w(T^-)+(\Psi'(\tau)-1)\mathring B_-^*\dd T+O(\eps).
\]
In particular $w$ stays bounded and its exit value is $w(T^-)-\mathring B_-^*\dd T+O(\eps)=w(T^+)+O(\eps)$ for the original join, by continuity of the graph connection. This is the full jump, even on a tilted graph.

Write $\phi_\eps=1-\int_T^{T+\eps}\sigma^2r\,\dd s=1+O(\eps)$ for the final slope, again with all angular derivatives of the error. In the affine parameter $\widetilde s=\phi_\eps s$ the end has $r=\widetilde s+u_\eps$ with $u_\eps=u+O(\eps)$ in every angular norm. The graph and rescaling laws give $\widetilde w=w+(sB^*-\Id)\dd\log\phi_\eps$, an $O(\eps)$ change. Both closed Maxwell pullbacks are preserved by the coordinate change. On the new tail $(r^2\widetilde w)'=-\dd u_\eps$ in $\widetilde s$, so the connections converge off the join and are uniformly $O((1+\widetilde s)^{-1})$ there.

It remains to fit after translating by $s_*$ in this normalization. The coframe part has the atom-free regularity described after Theorem~\ref{thm:abstract}. Put $z=\widetilde s-s_*$ and $d_T=\phi_\eps T-s_*$. The added current moment integrates only over $0\le z\le(d_T)_+$. At $\vartheta_*=1$ the double zero of $f$ gives $l(z)=z^3$ times a smooth function. Extending the inner current smoothly across its endpoint locally and substituting $z=v(d_T)_+$ exhibits the moment near a crossing as $(d_T)_+^4$ times a smooth function of the sky point, $(d_T)_+$ and the subcritical parameters. It is therefore $C^3$ across the crossing. Equation~\eqref{eq:map} gives $C^{2,\alpha}$ fixed points by the same first-order elliptic bootstrap, enough for \eqref{eq:boch}. The differentiated current identity above holds distributionally by the matching of the Maxwell pullbacks in \eqref{eq:chgauss}. Integration by parts against $W_Q$ has zero lower boundary term since $W_Q(0)=0$. Both sides are continuous across $d_T=0$ by the vanishing weight and bounded one-sided fields, so the identity holds there as well.

Consequently \eqref{eq:restart} holds for the rescaled data at every $s_*$. The layer contributes $O(\eps)$ to the integral of $\mathcal W$, and the tail is dominated by a constant times $(1+\widetilde s)^{-2}$, including its Coulomb term. Dominated convergence and uniform convergence of $u_\eps$ give \eqref{eq:restart} for the original appended data. Wherever equality is characterized below we use the exact join.

On the discarded interval use conservation of the electric flux and Cauchy--Schwarz on each affine level. By \eqref{eq:tangent},
\[
 \av{\mathcal W}\ \ge\ \av{r^2P^2}\ \ge\ Q^2/\av{r^2}\
                            \ge\ Q^2/(s+U_2)^2.
\]
Thus $2\En_*-\av{r_i^2p_0}\ge2Q-s_*+Q^2/U_2-Q^2/(U_2+s_*)$.
Choose $s_*=(Q-U_2)_+$, and add the volume contribution, obtaining
\begin{equation}\label{eq:chargedsharp}
 2\En_{\rm ch}\ \ge\
 2Q+\frac{(Q-U_2)_+^2}{U_2}+\nu U_2^3+\av{r_i^2 p_0}+\nu\mathcal B ,
\end{equation}
where
\[
 \mathcal B=\av{u^3}-U_2^3+
     3\av{\int_0^T((s+u)^2-r^2)\,\dd s}\ \ge0 .
\]
For $U_2\le Q$ the first three terms on the right are $U_2+Q^2/U_2+\nu U_2^3$. For $U_2\ge Q$ they are at least the value at $Q$. Since $U_2\ge\rad$, this proves the claim when $Q>\rad$. The minimum in \eqref{eq:chineq} follows by differentiation. Applying the result in every uniformization proves the Lorentz bound.

\paragraph{Finite equality.}
Use the rest sky. First suppose $\nu>0$. In the branch $Q\le\rad$ the volume inequality forces $u=\rad=r_i$ and $r=s+\rad$. For $Q>\rad$ equality in \eqref{eq:chargedsharp} forces $U_2=b_*$ and $\mathcal B=0$. Hence again $r=s+u$ with $u\equiv U_2=\rad$, so $\rad\ge a_e$. In both branches focusing gives $j=0$ and zero shear, so $q=r^2\gamma$ and $t=0$. In \eqref{eq:flat} the cost of the electric field alone is at least $Q^2/\rad$, by integrating $Q^2/(s+\rad)^2$. Thus $p_0=w=e_N=B_{\rm M}=0$ and $P=Q/r^2$ in the chosen duality frame. Equation \eqref{eq:cross} gives the asserted $p$.

Now let $\nu=0$ and take $\vartheta_*=\min(1,Q/\rad)$ in \eqref{eq:flatprice}. Equality in \eqref{eq:chineq} requires equality here. Since $\Theta>0$, \eqref{eq:chidentity} gives $\widehat v=0$ and then $z=0$ by its zero near trace. Thus $\zeta=0$, $M=0$, $\mJ E=0$, $p_0=0$, $j_N=0$, $\epsilon=C_0e^1$ and
\begin{equation}\label{eq:chrigid}
 P-t(V)=q_0D,\qquad B_{\rm M}+t_\perp(V)=0,\qquad
                    2w=q V',\qquad \T_N(\ell,\cdot)=0 .
\end{equation}
The connection formula follows from $\cw=\cw_*$ using \eqref{eq:comparison}, and the matter statement follows from \eqref{eq:cone} and $\mathcal N=0$. On the appended tail $t=0$, so $d=0$ if $Q>0$. At $Q=0$ this follows from \eqref{eq:J} there, as in Section~\ref{sec:finish}. Consequently $E''=0$ globally and \eqref{eq:moment} gives $A_\infty=a\Id$. We get $a=\rad$ and $Q=q_*$ by evaluating on $S_0$, even when $\vartheta_*=1$. This excludes equality for $Q>\rad$. The transverse constraint gives the stated $p$, and the converse follows by substitution. The Coulomb coefficient in \eqref{eq:chobs} cannot be decreased by the radial example. The coefficient $1/3$ remains sharp by taking $\mF=0$.

\paragraph{Sharpness below the extremal radius.}
Let $a_e>\rad$. Choose a smooth nonincreasing convex function $\chi$ on $[0,\infty)$ with $\chi(0)=1$ and $\chi=0$ on $[1,\infty)$, for instance by integrating twice from infinity a nonnegative bump of first moment one. Put
\[
 r=s+b_*-(b_*-\rad)\chi(s/\delta),\qquad
 q=r^2\gamma,\quad t=B_{\rm M}=w=0,\quad P=Q/r^2 .
\]
Then $r'\ge1$, $j_N=-r''/r\ge0$. Take $J_N=e_N=0$ and solve \eqref{eq:cross} from $p_0=0$. The metric at the end of Section~\ref{sec:finish} with $W=0$, $A=-rp/r'$ and $\mF=(Q/r^2)\dd s\wedge\dd y$ realizes these data. Both the field and its dual are closed. Beyond the layer $r=s+b_*$, and the doubled observation on any round cut there is
\[
 b_*+Q^2\int_0^\infty r^{-2}\,\dd s+\nu b_*^3+
      3\nu\int_0^\delta((s+b_*)^2-r^2)\,\dd s
 \ \longrightarrow\ b_*+Q^2/b_*+\nu b_*^3 .
\]
Indeed the layer contributes at most $\delta/\rad^2$ to the first integral. The outer region of the metric is Reissner--Nordstr\"om with cosmological constant $-3\nu$ and the corresponding mass. Only the directional matter condition on the cylinder has been imposed in this layer. Corollary~\ref{cor:pulse} gives a different construction attaining the same limiting mass at finite distance in smooth electrovacuum.

\paragraph{Limiting charges.}
At $\nu=0$, under the integral end hypothesis \eqref{eq:integrable}, take a sequence $r\to\infty$ on which $r^3\|e\|_{L^1}\to0$, which exists since $\int r^2\|e\|_{L^1}\,\dd r<\infty$. The extra term in \eqref{eq:chobs} tends to zero on this sequence by $P^2+B_{\rm M}^2\le e$ and the uniformization estimate in Theorem~\ref{thm:bondi}. This proves the invariant Bondi bound.

At $\nu>0$ the calculation of the boundary charge used only the differentiated expansion \eqref{eq:fg} and its trace relation. A Maxwell field smooth in the compactification has $P,B_{\rm M}=O(z^2)$ on the aligned cuts by the two physical normal factors and the area element. Thus the charged correction tends to zero. At equality, in the finite skies aligned with the limiting rest frame we have $\mathcal B\to0$ and $U_2\to b_*$ by \eqref{eq:chargedsharp} when $Q>\rad$. For $Q\le\rad$ we have the same conclusion by \eqref{eq:flatprice} with the volume term retained. The vanishing of the volume integral on every fixed compact affine interval forces $r=s+b_*$ in the limiting normalization. More explicitly the initial lengths $T_z$ of the finite experiments tend uniformly to infinity and their affine scalings tend to a positive smooth function by the transverse arrival. Since $r'\ge1$, $s+u_z-r$ is nonincreasing up to $T_z$. If $v''<0$ anywhere in the fixed affine coordinate of Theorem~\ref{thm:ads}, the slope loss gives a positive lower bound on this difference on an earlier open set, contradicting the vanishing volume integral. Hence $v''=0$, $u_z=r_{i,z}$, and the power mean equality gives $v(0)=b_*=\rad$. On fixed compact affine intervals the surplus of $\av{\mathcal W}$ over $Q^2/(s+U_2)^2$ tends to zero in integral since its integral over the whole appended sheet is nonnegative and tends to zero by \eqref{eq:flat}. Taking the limit on the compact intervals now gives the same radial fields by the finite equality calculation.
\end{proof}

\paragraph{Equality on a smooth infinite sheet.}
At $\nu=0$ assume \eqref{eq:smoothend} and use the rest sky as in Theorem~\ref{thm:equal}. Then \eqref{eq:optend} holds and \eqref{eq:flat} gives the rest energy. At equality the constrained fields are those on a regular null sheet of Reissner--Nordstr\"om, possibly tilted. The weaker hypothesis \eqref{eq:integrable} sufficed for the bound.

Indeed \eqref{eq:chrigid} and the vanishing statements preceding it still hold. Now \eqref{eq:moment} gives $A_\infty=c\Id-H$, so the fitted $b$ is smooth by this first-order equation and $b=\dd\psi$ by symmetry. In particular $H$ is the Hessian of $\psi$. In the basis with $b=d\,e^1$ at each sky point, the second row equation is $y''+(\lambda+2C_0^2)y=0$ by \eqref{eq:chrow}. Put
\[
 I(R,d)=\int_R^\infty \frac{d\,\dd y}{y^2D(y)},\qquad
 E_1=g(e^1-I_d H_1),\qquad
 E_2=R\left(\cos I\,e^2-\frac{\sin I}d H_2\right).
\]
Here $I_d$ differentiates at fixed $R$. These rows solve the two scalar equations with the required slopes and intercepts. In fact $(I_d)'=-g^{-2}$, $I'=-d/R^2$ and $R''/R-d^2/R^4=-\lambda-2C_0^2$. In each row the two scalar modes have respective leading terms $s+c$ and $1$, with errors $O(1/s)$, hence span the solution space. Use smooth limits at $d=0$. At fixed $R$, division of the rows by $g,R$ respectively gives the differential of
\[
                        \omega(R,x)=\exp_x(-I b^\sharp/d)
\]
in a frame parallel along that spherical geodesic, by the radial and transverse Jacobi fields of the unit sphere. This map has positive Jacobian $\det E/(gR)$ and degree one by contraction of the displacement. At $R=a$ it follows that $\rad=a$, and \eqref{eq:chrigid} gives $Q=q_*$ there. Thus strict overcharge again precludes equality.

To see the spacetime identification use $R,\omega$ and the retarded time
\[
 U_{\rm ret}=\psi-\int_R^\infty\frac{D^{-1}-1}{f}\,\dd y,\qquad
 g_{\rm RN}=-f\,\dd U_{\rm ret}^2-2\,\dd U_{\rm ret}\,\dd R+R^2\gamma,\qquad
 \mF=q_0\,\dd R\wedge\dd U_{\rm ret}.
\]
The quotient is regular also at a double root. Write $U_{\rm ret}=v_1$ temporarily. Then $f v_1'+D=1$, $v_1'=d^2/(R^2(1+D))$, and $\dd_x v_1$ at fixed $R$ is $d(e^1-I_d H_1)$. These identities give null generators orthogonal to the cuts and the induced metric $E^*E$, using $g^2=R^2-fd^2$. The generators are affine since their Killing energy is constantly one. At fixed $s$ we have
\[
 D\,\dd_x v_1-v_1'\dd_x R=dE_1/R,\qquad
                  f\,\dd_x v_1+\dd_x R=Y .
\]
For the second formula differentiate its left side to get $E^*X$ and use its zero initial value. The first gives $t=C_0 E_1$. The Killing field $\partial_{U_{\rm ret}}$ has screen projection $-V$. Contracting the Maxwell field with it, and wedging the two displayed identities, gives the first two equations of \eqref{eq:chrigid}. The Killing equation with one generator and one screen argument gives $2w=q V'$. Initially the Killing field is the other null normal, so $p_0=0$, and \eqref{eq:cross} determines $p$. Conversely these regular subcritical sheets have the stated vanishing sources, and \eqref{eq:moment} with $A_\infty=c\Id-H$ gives $M=0$ and $\av c=\av u$. Equation \eqref{eq:chidentity} gives equality.

\subsection{A measurement with finitely many angular moments}\label{sec:chresolution}

Measuring the mean squared flux and squaring finitely many measured flux components give different information. The distinction persists at a round observing section.

\begin{proposition}\label{prop:chresolution}
Fix $0<Q<a_0<R_0$ and an integer $N\ge1$. Consider the following readings at $S_1$. The metric is $R_0^2\gamma$, $\theta=2/R_0$, both shears and $w$ vanish, and the Maxwell field has only the normal electric component $P$. The spherical harmonics through degree $N$ of $P$ and $p$ agree with those on the radial solution of Theorem~\ref{thm:charge} with initial radius $a_0$ and charge $Q$ at $r=R_0$.

Among the cylinders of that theorem giving these readings, even requiring $p_0=0$, the supremum of $\rad$ is $a_+>a_0$ given by
\begin{equation}\label{eq:chres}
 a_++\nu a_+^3=a_0+\nu a_0^3+Q^2(1/a_0-1/R_0).
\end{equation}
Thus the sharp upper bound with these data is the one from the uncorrected observation \eqref{eq:mass}. The supremum is unchanged if the entire cylinder must have a smooth electrovacuum neighborhood.
\end{proposition}

\begin{proof}
The right side of \eqref{eq:chres} is twice the energy of \eqref{eq:mass} from the given readings. It is less than $R_0+\nu R_0^3$ since $Q^2<a_0R_0$. Theorem~\ref{thm:finite} gives the upper bound, with strict inequality since the Maxwell flux is nonzero.

Use $0<u(x)<R_0$ and $G(x)$ of mean $Q$. On $y=0$ take the first cut $r=u(x)$ and the last $r=R_0$ in the auxiliary metric
\[
 -A\,\dd y^2-2\,\dd y\,\dd r+r^2\gamma,\qquad
 A=1-\frac{\mathcal M(x)}r+\frac{G(x)^2}{r^2}+\nu r^2,\qquad
 \mathcal M=u+\nu u^3-u\Delta_\gamma\log u+G^2/u .
\]
On constant $r$ sections, $\ell=\partial_r$, $n=\partial_y-A\partial_r/2$, $p=-A/r$, both shears and $w$ vanish. Equation \eqref{eq:graph} gives $p_0=0$. Set $t=B_{\rm M}=0$, $P=G/r^2$ on the cylinder. The two Maxwell constraints hold and \eqref{eq:focus}--\eqref{eq:cross} give $\T_N(\ell,\cdot)=0$. The uncorrected doubled energy density at the last cut is
\[
          \mathcal M-G^2/R_0
    = u+\nu u^3-\Delta_\gamma u+|\dd u|^2/u+G^2(1/u-1/R_0) .
\]

Choose a finite set of points whose equal-weight average integrates every spherical harmonic through degree $N$. For an elementary construction take $N+1$ Gauss--Legendre nodes on $[-1,1]$ and perturb them slightly to distinct rational nodes. The weights integrating the first $N+1$ monomials for $\dd z/2$ remain positive by the Vandermonde system and are rational. On each latitude of height one of these nodes place equally spaced points in a number proportional to its weight and greater than $N$. This integrates all nonzero azimuthal modes in the band as well.

About each point take identical disjoint caps of radius $\delta$. Outside the caps put $u=v$, a constant close to $a_+$. At distance $\rho\le\delta^2$ from the center put $u=R_0(1-\delta^8)$. Interpolate by a fixed smooth cutoff in $\log(\rho/\delta^2)/|\log\delta|$. Take $G$ to be a sum of identical smooth radial bumps supported in the inner caps, normalized to mean $Q$, obtained by rescaling a fixed nonnegative bump. Then
\[
       \av{|\dd u|^2}=O(|\log\delta|^{-1}),\qquad
       \av{G^2}=O(\delta^{-4}),\qquad
       \av{G^2(1/u-1/R_0)}=O(\delta^4).
\]
Both the energy density and $G$ are constants plus sums of identical radial profiles at the chosen centers. Integration of such a profile against a degree-$j$ harmonic is a scalar depending only on $j$ and the profile times the harmonic at the center, by azimuthal averaging there. All their modes of degrees $1$ through $N$ vanish exactly. The mean energy density tends to $v+\nu v^3$ uniformly for $v$ near $a_+$. By continuity choose $v\to a_+$ giving the exact prescribed mean. This fixes all the readings, with $\rad=\av{u^2}^{1/2}\to a_+$.

The auxiliary metric gives only the required contractions on the sheet. Corollary~\ref{cor:E1} constructs the smooth electrovacuum neighborhood, with the same optical data and the full required Maxwell tensor at the observation. This proves the result in both classes.
\end{proof}

\appendix
\section{Realization in smooth electrovacuum}\label{app:electro}

We show that the sharpness examples occur in smooth solutions of the Einstein--Maxwell equations, or of the vacuum equations, on a neighborhood of an entire finite cylinder. The auxiliary metrics used above were convenient for computing optical data, but their unmeasured Einstein contractions need not have the correct values. We now allow transverse derivatives of the metric to evolve. The only wave existence input will be ordinary smooth spacelike Cauchy theory for quasilinear wave equations with a common Lorentzian principal metric. All constructions are local to a compact cylinder; no common neighborhood thickness is asserted along a sequence of data.

\emph{Constraint data.} An \emph{electrovacuum constraint datum} on $[s_-,s^+]\times\sph$ consists of smooth fields $q,w,p$ and $P,B_{\rm M},t$ on the constant-$s$ sections, defined on a slightly larger interval, with $q$ Riemannian, such that \eqref{eq:focus}, \eqref{eq:mom}, \eqref{eq:cross} and \eqref{eq:chgauss} hold with the Maxwell sources \eqref{eq:chsquare} only, $j=|\epsilon|^2$, $J_m=2(Pt-B_{\rm M}t_\perp)$, $e=P^2+B_{\rm M}^2$, and such that the tangential field comes from a smooth one-form $\alpha$ on the cylinder, $t=\partial_s\alpha$, $B_{\rm M}\dd A_q=\dd_x\alpha$. The vacuum case is $P=B_{\rm M}=t=0$, $\alpha=0$. For a positive function $\kappa$ write $\operatorname{osc}\kappa=\max\kappa/\min\kappa$.

\begin{proposition}\label{prop:corner}
Let $\nu\ge0$, $\Lambda=-3\nu$, $s_-<s_+<s^+$, and let an electrovacuum constraint datum on $[s_-,s^+]\times\sph$ be given whose connection is exact on the two levels $s=s_\pm$, say $w|_{s_\pm}=-\dd\log\kappa_\pm$ with $\kappa_\pm>0$, and such that $(s_+-s_-)\operatorname{osc}\kappa_-<s^+-s_-$. Let $\mathring\chi$ be a smooth trace-free symmetric tensor and $\eta$ a smooth one-form on the level $s_-$ (with $\eta=0$ in the vacuum case). Then for every $s_1<s_2<s_+$ with $(s_+-s_1)\operatorname{osc}\kappa_+<s_+-s_-$ there is a smooth Lorentzian manifold solving
\[
 \operatorname{Ric}=\Lambda g+
 2(\mathcal F_{\mu\lambda}\mathcal F_\nu{}^\lambda
                 -g_{\mu\nu}\mathcal F^2/4),\qquad
 d\mathcal F=d{*}\mathcal F=0
\]
on a neighborhood of $[s_1,s_2]\times\sph$ as a null hypersurface, with affine $\ell=\partial_s$, $\ell\cdot n=-1$, inducing the given $q,w,p,P,B_{\rm M},t$ on the constant-$s$ sections, with $\mathcal F=0$ in the vacuum case ($\eta=0$). On these sections the trace-free part of the second form along $n$ and $\mathcal F(n,\cdot)|_{TS}$ are the solutions of their linear transport equations along the generators, obtained from the trace-free screen components of the Einstein equations and the tangential Maxwell equations, with initial values $\mathring\chi$ and $\eta$ at $s=s_-$ in the normalization $\kappa_-\ell$, $\kappa_-^{-1}n$.
\end{proposition}

The two conditions on $\operatorname{osc}\kappa_\pm$ only ensure that the two affine rescalings below have common leg lengths; they hold trivially when $\kappa_\pm$ are constant. The proof occupies Sections~\ref{sec:legs}--\ref{sec:crossing}; the realizations used in the body of the paper follow in Section~\ref{sec:apps}.

\subsection{Wave gauge and data on crossing legs}\label{sec:legs}

\emph{Normalization at the lower corner.} Replace $\ell$ by $\kappa_-\ell$ and $n$ by $\kappa_-^{-1}n$, with affine parameter $v=(s-s_-)/\kappa_-(x)$. The constant-$v$ sections are graphs over the constant-$s$ ones, and the graph and rescaling laws of Section~\ref{sec:obs} transform the datum into constraint data on them, now with zero connection at $v=0$. One way to check this without a development in hand is to realize the original data and their three Einstein contractions by the ambient metric at the end of Section~\ref{sec:finish}---taking $A=0$ and $\partial_y q|_{y=0}=(p-\dv_q W)q$ (with $q W'=2w$) so no division by $\theta$ occurs---with the Maxwell tensor prescribed along the sheet and arbitrary remaining components: the contraction equality $\T(\ell,\cdot)=\T^{\rm M}(\ell,\cdot)$ persists under the changes of frame, and the two closed pullbacks supply the Maxwell equations in the new cuts. By hypothesis there is $V_1$ with $\max_x(s_+-s_-)/\kappa_-<V_1<\min_x(s^+-s_-)/\kappa_-$, so the rescaled data are defined for $0\le v\le V_1$ and this range covers $s_-\le s\le s_+$ on every ray.

Use coordinates $(u,v,x)$ for this proof only. The initial cross consists of $H=\{u=0,\ v\ge0\}$ and $H'=\{v=0,\ u\ge0\}$. $H$ is a long compact leg and $H'$ a short one. Work on intervals slightly longer than needed. On both prescribe all metric components
\[
                       g|_{\mathrm{leg}}=-2\,du\,dv+q .
\]
This notation specifies the full component matrix, including transverse components. Let $D$ be the connection of $-2du\,dv+\gamma$. Use a one-form potential $a$, $\mathcal F=da$, gauge sources $h_\mu,\psi$ on the product, and
\[
 C_\nu=g^{\alpha\beta}(D_\alpha g_{\beta\nu}-D_\nu g_{\alpha\beta}/2)-h_\nu,
 \qquad \Upsilon=g^{\alpha\beta}D_\alpha a_\beta-\psi .
\]
The reduced equations are
\[
 \operatorname{Ric}_{\mu\nu}-\nabla_{(\mu}C_{\nu)}
       =\Lambda g_{\mu\nu}+\mathcal T_{\mu\nu}^{\mathrm{M}},
 \qquad \nabla^\mu\mathcal F_{\mu\nu}+\partial_\nu \Upsilon=0 .            \tag{E2}
\]
Their principal parts are respectively $-g^{\alpha\beta}D_\alpha D_\beta g/2$ and $g^{\alpha\beta}D_\alpha D_\beta a$. The second formula uses $D$ in the definition of $\Upsilon$, so no second derivative of $g$ occurs in the reduced Maxwell equation. All remaining terms are smooth in the fields and at most quadratic in their first derivatives. The gauge source derivatives are prescribed.

On $H$ use $\ell=\partial_v,n=\partial_u$, interchange $u,v$ on $H'$. Denote the targets on either leg by $\theta,p^\circ,w^\circ,P^\circ$, with $P^\circ=\mathcal F_{\ell n}$. Give the potential on the legs with $a_\ell=0$. Its tangential curl gives $t=\mathcal F_{\ell A}dx^A$ and the magnetic density. Require the optical focusing, momentum and transverse trace equations and both Gauss laws in Section~\ref{sec:charge} and Section~\ref{sec:obs} for these targets in affine parametrization. Require agreement of the full metric and all potential components at the corner in this gauge, including the angular potential itself. At the corner the $p^\circ$ on either leg equals the other $\theta$, the electric scalars are opposite, the tangential two-forms agree, and both $w^\circ$'s vanish. The last specialization suffices here and permits the component gauge just imposed. Prescribe on each leg
\[
 \begin{aligned}
 h_\ell&=-\theta,\qquad h_n=-p^\circ,\qquad
 h_A=q^{BC}(D_Bq_{CA}-D_A q_{BC}/2)-2w_A^\circ,\\
 \psi&=P^\circ-2\partial_\ell a_n+q^{AB}D_Aa_B .
 \end{aligned}                                                       \tag{E3}
\]
All quantities on the right are target data or tangential derivatives. The two values of $\psi$ at the corner agree if the two tangential derivatives there give $\mathcal F_{\ell n}=P^\circ$. The $h$'s agree by the stated matching. Extend these sources smoothly to a neighborhood, which requires only agreement of their values where the two hypersurfaces meet.

\emph{The leg data.} On $H$ take $v$ as above, the rescaled $q,p^\circ,w^\circ,P^\circ$ as targets, and the potential with $a_u=a_v=0$ and tangential components $\alpha$. Put $P_-=P^\circ|_{v=0}$ and $\alpha_-=\alpha|_{v=0}$. On $H'$ set
\[
 \begin{gathered}
  a_u=0,\quad a_v=-uP_-,\quad a_A=(\alpha_-)_A+u\,\eta_A,\\
  q=\rho(u,x)^2\hat q(u,x),\qquad
  \rho(0)^2=\frac{\dd A_q}{\dd\Omega_\gamma}\Big|_{v=0},\quad 2\rho_u(0)/\rho(0)=p^\circ(0),
 \end{gathered}
\]
where $\hat q$ is any smooth area-normalized shape with $\hat q(0)=q/\rho(0)^2$ at the corner and initial trace-free derivative $2\mathring\chi/\rho(0)^2$, and the last target is that on $H$. Solve the focusing equation of $H'$, with its shear and $j=|\eta|_q^2$, for $\rho$ on short $u$. Use $-P_-$ initially on $H'$, then solve electric Gauss, momentum and transverse trace with the matched initial values; the magnetic density on $H'$ is that of $\dd_x a$, which agrees with the one on $H$ at the corner. Positivity of the metric on this short leg follows by continuity. All corner conditions above hold, so these are compatible smooth inputs for (E3), and the trace-free transverse second form and $\mathcal F_{uA}$ of $H$ at the corner are $\mathring\chi$ and $\eta$.

\subsection{Full transverse jets and the constraints}

We require an approximate solution of (E2) whose reduced equations vanish to every order on both legs. It can be constructed by transport over the two given finite intervals. We give details since formal first normal jets for general quasilinear systems can blow up even when the intrinsic metric stays regular.

On $H$, restriction of the principal operator is $-2\partial_v\partial_u+q^{AB}D_A D_B$. Thus (E2) is an ODE in $v$ for the first $u$ derivatives of all unknowns, starting at their corner values from $H'$. Locally solve this ODE. For the resulting jets one can take the ordinary tensor contractions of (E2) on the leg. In particular
\[
 \begin{aligned}
 \kappa&=\tfrac12\partial_u g_{vv},\quad w_A=\tfrac12\partial_u g_{vA},
 \quad p=\tfrac12 q^{AB}\partial_u q_{AB},\\
 C_v&=-2\kappa,\quad C_A=-2(w-w^\circ)_A,\quad C_u=-(p-p^\circ),
 \quad \Upsilon=P-P^\circ .
 \end{aligned}                              \tag{E4}
\]
Here $\nabla_\ell\ell=\kappa\ell$, and $P=\partial_v a_u-\partial_u a_v$. The product connection in the gauge permits the formulas in any angular chart.

The $vv$ equation and target focusing give $\kappa\theta=-2\partial_v\kappa+2\kappa^2$. Its initial value is zero, so $\kappa=0$. Maxwell's $v$ equation reads
\[
 \partial_v P+\theta P-\operatorname{div}_q t+\partial_v \Upsilon=0
\]
with the divergence using $q$ to raise the index. The target Gauss law makes $2\partial_v(P-P^\circ)+\theta(P-P^\circ)=0$. The initial difference is zero. Thus $\Upsilon=0$, and the magnetic equation already holds by tangential exterior differentiation. The $vA$ residual from the target momentum equation is
\[
 (\partial_v+\theta)(w-w^\circ)_A
     =\tfrac12\partial_v C_A-B^D{}_A C_D .
\]
Since $C_v=0$ identically here and the corner $w$ is zero by the two component gauges, (E4) forces $C_A=0$. Finally the residual of the transverse trace is
\[
 (\partial_v+\theta)(p-p^\circ)
   =\tfrac12 q^{AB}\nabla_A C_B=-\tfrac12\theta C_u .
\]
In this contraction $\Gamma^u_{AB}=(qB)_{AB}$. The remaining Maxwell stress is fixed by $t,P,B_{\mathrm{M}}$. In particular $q^{AB}\mathcal T^{\mathrm{M}}_{AB}/2=P^2+B_{\mathrm{M}}^2$ independently of the unconstrained electromagnetic components. Once again (E4) forces $C_u=0$. The same arguments with $u,v$ interchanged hold on $H'$.

For existence over the full intervals, it remains to bound the other first transverse derivatives. There is a useful triangularity check. Assign to each lowered index weight $+1,-1,0$ for $u,v,A$ respectively, including the differentiation index. Raising, lowering and contracting at the leg preserve total weight since $g|_H=-2du\,dv+q$. In (E2) the known product curvature is angular. The nonzero tangential first derivatives and the prescribed gauge $h$ have weight at least $-1$, since $a_v=0$ and all nonangular metric components are constant on the leg. Differentiated gauge sources enter as known inhomogeneities. The only transverse first derivative of negative weight is $\partial_u g_{vv}=0$. The weight zero ones, $\partial_u g_{vA}$ and $\partial_u a_v$, have been determined above. An equation for the derivative along $v$ of a first transverse jet of weight $k\ge1$ has weight $k-1$. In its terms involving transverse derivatives all derivative factors have weight at least $-1$, there are at most two such factors, and every undifferentiated metric or inverse metric has zero weight on nonzero components. In the reduced Maxwell equation the terms containing derivatives of $a$ are $Dg\,Da$ contractions besides the principal part. In the Einstein equation the nonprincipal differentiated terms are $Dg\,Dg,\ h\,Dg,\ Dh$, and the Maxwell stress quadratic in $Da$. Consequently no transverse derivative of weight greater than $k$ occurs, and one of weight $k$ occurs only linearly. Solve successively the linear systems for weights one, two and three. Their coefficients are smooth on the whole compact leg. Together with (E4) this excludes first-jet blowup. On the other leg exchange weights and use $a_u=0$ there.

For order $k\ge2$ differentiate (E2) $k-1$ times in the transverse coordinate and restrict. The $k$-th transverse derivatives satisfy a linear ODE along the generator with known coefficients. The terms $g^{uu}\partial_u^2$ and $g^{uA}\partial_u D_A$ cannot introduce higher or angularly differentiated unknowns on $H$, since both coefficients vanish there. Pure normal corner values are supplied by the other leg. All mixed corner jets agree. Indeed a mixed derivative of orders $i,j\ge1$ is determined by differentiating the wave equation $i-1,j-1$ times at the corner, using only lower total normal orders and angular derivatives. This is the same recursion on both sides.

Obtain smooth fields $\widehat{\mathfrak u}=(\widehat g,\widehat a)$ with these jets by Borel extension. One may continue the two leg data a little beyond their intervals, including to negative parameters for the formal computation. First extend the $u$ jets along $H$. The remaining discrepancies of the $v$ jets on $H'$ are flat in $u$ at zero by the mixed-jet compatibility. The usual Borel sum in $v$, multiplying each Taylor term by a cutoff at its own small $v$ scale, preserves flatness on $H$ by smooth convergence of every derivative. The fields now have reduced residual flat on both legs. On the legs $C=\Upsilon=0$. No existence theorem for characteristic data has yet been used.

\subsection{From the jets to an exact long one-sided slab}

The following cutoff construction avoids any dependence on a long-strip double-null theorem for the coupled system. The two characteristic directions are both essential here.

Write $T=u+v$, $Z=v-u$. Extend the approximate fields, the prescribed sources and the product connection to a longer product, leaving them unchanged in a thin collar of the two data legs. Use $-2du\,dv+\gamma$ and zero potential away from a compact set. The metric can be chosen uniformly Lorentzian with $T$ temporal, bounded causal speeds in $T$, and both coordinate axes null everywhere, with future tangent generators $\partial_v$ on $u=0$ and $\partial_u$ on $v=0$. Indeed on either leg the only departure from the product is its positive angular block. On a sufficiently thin neighborhood the other components are close to their product values. A smooth cutoff to the product preserves all these properties. One can work on $\mathbb R_Z\times S^2$, or on a circle in $Z$ chosen so long that neither the forcing below nor the relevant bounded causal cones reach the identification.

Denote by $\mathcal P$ the pair of reduced left sides minus right sides in (E2), and $\mathfrak R=\mathcal P(\widehat{\mathfrak u})$. Take $V_1$ as in Section~\ref{sec:legs}, in the interior of the long leg and beyond the required interval. Let $\chi_v(v)=1$ on $[0,V_1]$, supported before the end of the slightly longer leg on the positive side, and $\chi_u=1$ near $[0,1]$, zero on $[2,\infty)$, with smooth cutoffs. Fix the approximate fields and the source extensions first. With $\eps>0$ small enough that $2\eps$ lies inside the short leg, solve
\[
 \mathcal P(\mathfrak u)=\mathfrak R-\mathbf1_{\{u\ge0,v\ge0\}}\,
                           \chi_u(u/\eps)\chi_v(v)\mathfrak R .              \tag{E5}
\]
Use Cauchy data of $\widehat{\mathfrak u}$ at $T=-1$. The second term on the right is smooth by flatness along \emph{both} legs. Its norm in every fixed $C^k$ is $O_{k,N}(\eps^N)$ for every integer $N$, by Taylor expansion in $u$ on the compact $v$ range absorbing all cutoff derivatives. For the unmodified source $\mathfrak R$ we already have the smooth solution $\widehat{\mathfrak u}$. The usual finite-time Cauchy stability theorem therefore gives smooth solutions of (E5) through, for example, $T=V_1+1$ for sufficiently small $\eps$, close to $\widehat{\mathfrak u}$ in $C^1$. Equivalently cover that fixed compact time interval by the ordinary spacelike local existence intervals of the background at a fixed sufficiently high Sobolev order. A finite iteration gives continuation and closeness, and the differentiated wave energy estimates propagate higher smoothness. The forcing is prescribed in the reduced system and has no gauge compatibility requirement away from the region where the right side is zero.

The difference $\mathfrak u-\widehat{\mathfrak u}$ satisfies a linear wave system with principal metric $\widehat g$, smooth lower-order coefficients and forcing supported in the closed future quadrant $u,v\ge0$. To see this, use the principal operator of $\widehat{\mathfrak u}$ on the difference and treat $(g^{-1}-\widehat g^{-1})D^2 \mathfrak u$ as a zeroth-order matrix times the difference. Thus finite propagation for the \emph{known} metric gives zero difference outside that quadrant. Its future cannot cross either axis to the negative side. For example the minimum of $du/dT$ on normalized future causal tangent vectors is zero on $u=0$, and bounded below by $-C|u|$ nearby by smoothness of the cone. The normalized cone sections are ellipsoids varying smoothly, so this extremal speed is locally Lipschitz. Gronwall gives the barrier. The same holds for $v$. In particular $\mathfrak u$ and $\widehat{\mathfrak u}$ have the same full jets on both legs.

In $0\le u\le\eps,\ 0\le v\le V_1$ the solution now solves the unforced reduced equations. Taking the divergence of the second equation gives $\square_g \Upsilon=0$ by antisymmetry. By the contracted Bianchi identity and $\nabla^\mu\mathcal T^{\mathrm{M}}_{\mu\nu}=-2\mathcal F_\nu{}^\lambda\nabla_\lambda \Upsilon$, the trace-reversed first equation gives $\square_g C_\nu+\operatorname{Ric}_\nu{}^\lambda C_\lambda=4\mathcal F_\nu{}^\lambda\nabla_\lambda \Upsilon$. In particular the system for $(\Upsilon,C)$ is homogeneous and linear with smooth coefficients. Both fields have zero values on the legs by (E4). They vanish to all orders there by the same normal transport recursion for this wave system, starting with mixed corner data determined by zero values on both legs. Extend them by zero outside the quadrant. This is a smooth homogeneous wave solution wherever we have just used the unforced reduced equations inside the quadrant, and also on the exterior side.

Take $T\le V_1$ and $0\le u\le\eps'$ for $\eps'>0$ sufficiently small. The past cone down to $T=-1$ remains in the region of this zero-extended homogeneous equation. Indeed inside the quadrant $v\le T\le V_1$, and the barrier $du/dT\ge-Cu$ now for $g$ gives $u_{\mathrm{past}}\le u_{\mathrm{now}}\exp(C(V_1+1))$ until reaching an axis. Choose $\eps'$ with this upper bound less than $\eps$. After exiting the quadrant to the past the cone cannot reenter. Cauchy uniqueness gives $C=\Upsilon=0$ on this narrower slab. There (E2) is the full Einstein--Maxwell system. In particular we have a genuine smooth solution up to $H$ on one side along the required compact interval.

\subsection{Crossing the characteristic surface smoothly}\label{sec:crossing}

A second use of the construction, in the opposite time orientation, gives an open neighborhood. It must match \emph{all} jets of the first solution, not just the optical readings.

\emph{Normalization at the upper corner.} Replace $\ell,n$ by $\ell_+=\kappa_+\ell$ and the graph-adapted transverse null normal $n_+=\kappa_+^{-1}(n+k^\sharp+\tfrac12|k|_q^2\ell)$ (with $k=-V\,\dd\kappa_+$, reducing to $\kappa_+^{-1}n$ at $V=0$) near the level $s=s_+$, which lies strictly inside the one-sided slab along $H$, and put $V=(s_+-s)/\kappa_+(x)$ on $H$. In this normalization the connection vanishes at $V=0$. By hypothesis there is $V_2$ with $\max_x(s_+-s_1)/\kappa_+<V_2<\min_x(s_+-s_-)/\kappa_+$, so the reversed long leg $0\le V\le V_2$ stays in the slab and covers $s_1\le s\le s_+$. On it the reversed generators are $-\ell_+,-n_+$. Define $U$ near $H$ by shooting the null geodesics with initial tangent $-n_+$ from $H$, with transported angles; the field $-n_+$ points out of the known side, so $U\le0$ is the known collar. At $V=0$ shoot a short transverse null hypersurface into the known region, affinely parametrized by $U\le0$ with tangent $-n_+$ at the corner. We can use coordinates with full component gauge $-2dU\,dV+q$ on both legs, leaving the values and first coordinate derivatives on $H$ unchanged. Here is the compatibility check. Prescribe $\partial_V$ along the new transverse leg to be its other null normal. At the corner the two mixed coordinate derivatives so prescribed agree because $\nabla_{-\ell_+}(-n_+)=w_+^\sharp=0$ on $H$ there, and $\nabla_{-n_+}(-\ell_+)$ for the normalized transverse-leg frame is its own connection vector, also zero. These corner connections are opposites by differentiation of the normalization. In coordinates the same Christoffel term occurs in both mixed derivatives. Thus the needed corrections to the value and the $V$ derivative of the simple reversal map on $V=0$ are both $O(U^2)$. Add them as a constant and a linear term in $V$ times a cutoff equal to one near zero. Use the product exponential chart on the sphere factor to make this construction globally in angle. It gives a diffeomorphism on a thinner collar and changes no first jet of the coordinates along $H$.

\emph{Potential gauge.} Along the reversed generators the potential component $a_V$ vanishes on $H$, since $a_\ell=0$ there. A gauge function zero on $H$, with first $U$ derivative $-a_U|_H$, kills the other normal component on $H$ and leaves the tangential components there unchanged. By adding further the differential of $-\int_0^U a_U(t,0,x)\,dt$ times a cutoff in $V$ inside the differential, arrange $a_U=0$ on $V=0$. This gauge function is $O(U^2)$.

On $V=0$ extend the actual potential components smoothly to $U>0$, keeping $a_U=0$. Extend the area-normalized angular metric smoothly, preserving the determinant, and solve for its scale by affine focusing with the new tangential Maxwell field. Use the matched corner data to integrate Gauss, momentum and transverse trace. On $U\le0$ of this transverse leg all quantities so constructed agree with the actual solution by uniqueness of these transport equations. Thus the full leg data and targets extend smoothly across the corner. On $H$ keep the actual data, with their reversed orientation. They still satisfy the hypotheses of (E3).

In the known region take $h,\psi$ to equal the actual contracted connection difference and the product divergence of the actual potential in these \emph{new} coordinates and gauge. They satisfy (E3) on both known leg pieces. Extend them smoothly across $U=0$, requiring the values in (E3) on the new part of $V=0$. This is possible because any discrepancy there after an ordinary smooth extension is flat in $U$ at the corner and can be corrected by multiplying it by a cutoff in $V$. The correction is zero on $U\le0$, and the extension matches every jet of both sources on the long leg. Apply the one-sided construction with this pair of legs and these gauges to obtain the exact solution on $U\ge0$. Its transverse jets on $H$ agree with those of the known solution. Indeed they obey exactly the same reduced transport equations, with the same differentiated gauge sources and the same initial values from the transverse leg. Hence the two solutions paste smoothly across $H$. Restrict to a neighborhood of $[s_1,s_2]\times\sph$, strictly inside the reversed long leg, retaining open margins at the ends. The transverse fields on $H$ are those of the first solution, which by Section~\ref{sec:legs} and the transport along $H$ start from $\mathring\chi,\eta$. This proves Proposition~\ref{prop:corner}. Zero corner connection was essential to this component gauge; the proposition imposes it only at the two auxiliary corners and makes no assertion about simultaneously preserving arbitrary boosted or twisted frames.

\subsection{The realizations}\label{sec:apps}

\begin{corollary}\label{cor:E1}
Let $0<r_0<R_0<r_1$, $G,\mathcal M$ smooth real functions on the unit sphere and $\Lambda=-3\nu$. Set
\[
 A=1-\frac{\mathcal M(x)}r+\frac{G(x)^2}{r^2}+\nu r^2 .
\]
There is a smooth Lorentzian manifold solving the Einstein--Maxwell equations of Proposition~\ref{prop:corner} on a neighborhood of $[r_0,r_1]\times \sph$ as a null hypersurface, with affine $\ell=\partial_r,\ \ell\cdot n=-1$ and, on the constant-$r$ sections,
\[
 \begin{aligned}
 q&=r^2\gamma,\quad w=0,\quad
 B_\ell=\frac{1}{r}\operatorname{Id},\qquad
 B_n=-\frac{A}{2r}\operatorname{Id},\\
 \mathcal F_{\ell n}&=G/r^2,\quad
 \mathcal F_{\ell A}=\mathcal F_{AB}=0,\quad
 \mathcal F_{nA}=\frac12(1/r-1/R_0)\partial_A G .
 \end{aligned}\tag{E1}
\]
\end{corollary}
Here the two $B$'s are mixed null second forms. In particular the complete Maxwell tensor at $R_0$ has only the normal electric component. This statement concerns a single null hypersurface. It implies neither a shear-free geodesic foliation on an open set nor a global source-free completion with a regular center.

\begin{proof}
Take $s=r$ and the electrovacuum constraint datum $q=r^2\gamma$, $w=0$, $p=-A/r$, $P=G/r^2$, $t=B_{\rm M}=0$, $\alpha=0$ for $r>0$. Focusing and momentum are immediate, both Gauss laws hold, and
\[
 (r^2p)'=-1+G^2/r^2-3\nu r^2
\]
is the required transverse equation. Apply Proposition~\ref{prop:corner} with $s_-=r_-\in(0,r_0)$, $s_+=r_2>r_1$, $\kappa_\pm=1$, $\mathring\chi=0$ and $\eta=\eta_-=\tfrac12(1/r_- -1/R_0)dG$. It remains to compute the transverse fields from their transport equations. In the component gauge on $H$, put $B_{AB}=\tfrac12\partial_v q_{AB}=q_{AB}/r$, $S_{AB}=\tfrac12\partial_u q_{AB}$. The zero connection and affine normalization give $\partial_u g_{vA}=\partial_u g_{vv}=0$. The screen Ricci equation reduces to
\[
 \operatorname{Ric}_{AB}=\operatorname{Ric}(q)_{AB}
                   +2\partial_v S_{AB}+p B_{AB}-2 S_{AB}/r .
\]
Indeed $\Gamma^u_{AB}=B_{AB}$ and $\Gamma^v_{AB}=S_{AB}$. Differentiating the first in $u$ contributes $\partial_v S_{AB}+(\partial_u g_{uv})B_{AB}$. The extra factor cancels against the trace Christoffel term $(p-\partial_u g_{uv})B_{AB}$. The other trace contributes $2S_{AB}/r$, and the two mixed products together give $-4S_{AB}/r$. The Maxwell screen stress is pure trace because $t=0$. Thus the trace-free part of $S$ solves $(S^{\mathrm{tf}})'=S^{\mathrm{tf}}/r$, with zero initial value from $H'$. It stays zero.

For $\eta_A=\mathcal F_{uA}$ and $t_A=\mathcal F_{vA}$, closedness and the screen divergence give on this leg
\[
        \partial_v\eta-\partial_u t=-d_xP,\qquad
        \partial_v\eta+\partial_u t=0 .
\]
In the divergence use $\partial_u g^{uu}=\partial_u g^{uA}=0$, $t=\mathcal F_{AB}=0$, and constancy of $\sqrt{\det q}\,q^{AB}$ in $v$. Consequently $\eta'=-dG/(2r^2)$, and its initial value $\eta_-$ gives (E1). This calculation explains why the second leg was based at $r_-$ with a specified, generally nonzero, tangential Maxwell field.
\end{proof}

For the finite-band example of Proposition~\ref{prop:chresolution} take $r_0<\min u$, $r_1>R_0$, and
\[
          \mathcal M=u+\nu u^3-u\Delta_\gamma\log u+G^2/u .
\]
The graph transformation gives $p_0=-A(u,x)/u+\Delta_\gamma\log u/u=0$ on $r=u(x)$. All readings and area formulas of Proposition~\ref{prop:chresolution} remain exactly the same. Thus the supremum there is unchanged in the genuine Einstein--Maxwell class. This includes arbitrary smooth cap profiles. No analytic approximation of their harmonics is necessary. The cut carries nonconstant large field even though its low modes are fixed: the invariant $(\operatorname{Ric}-\Lambda g)_{\mu\nu}(\operatorname{Ric}-\Lambda g)^{\mu\nu}=4P^4$ on the measuring cut is unbounded along the cap sequence. A nonzero electric charge also precludes a compact regular source-free filling of the sphere by Stokes' theorem.

\subsubsection*{The infimum below the extremal radius}

The proposition also proves sharpness of the finite bound in Theorem~\ref{thm:charge} in smooth electrovacuum, with zero shear along the expanding generators. We use a single Maxwell field.

Fix $b_*>\rad>0$, total charge $Q$, and the unit round sky $\gamma$. We use $b_*=a_e$ when the minimum is at the extremal radius above $\rad$. Write $x=\cos\vartheta$. Choose $0\le c(x)\le1$ smooth, equal to one except on fixed small polar caps and zero near both poles, and
\[
 \omega=c(x)\,dx/\sqrt{1-x^2}.
\]
This is a smooth exact one-form of norm $c$. Choose a real nonzero bump $f\in C^\infty_c(1,2)$ of integral zero, with $F(y)=\int_0^y f(z)dz$. With $y=s/\delta$, set
\[
 \begin{aligned}
 q&=r^2\gamma,\qquad t=(k/\delta)f(y)\omega,\qquad B_{\mathrm{M}}=0,\\
 r^2P&=Q+k F(y)\operatorname{div}_\gamma\omega,\\
 r_{yy}&=-k^2 c(x)^2 f(y)^2/r,\qquad
 r(2)=b_*+2\delta,\quad r_y(2)=\delta .
 \end{aligned}                                                       \tag{E6}
\]
For $s\ge2\delta$ use $r=b_*+s$. The two Maxwell laws and the affine focusing equation hold. A tangential potential on the sheet is $k F(y)\omega$. This compact pulse redistributes the electric density temporarily and returns it to its original constant value $Q$. Its focusing is finite in the rescaled variable.

Choose $k=k(\delta)>0$ so $\langle r(0)^2\rangle=\rad^2$. To justify this, first set $\delta=0$ and $c=1$ in the radius equation. On the positive branch $r$ is concave, increasing, and $r(0)$ decreases continuously from $b_*$ to zero as $k^2$ is increased to a finite threshold. Indeed the first loss of positivity is at zero, and $r_y(1)\ge k^2\int f^2/b_*$ while $r(1)\le b_*$, with $r$ linear below 1. Strict decrease follows since $\mathcal Z=-\partial_{k^2} r$ obeys $\mathcal Z_{yy}=k^2f^2\mathcal Z/r^2+f^2/r$ with zero data at 2, so $\mathcal Z(0)>0$ by backward Volterra iteration. Take $k_1$ giving $r(0)=\rad/2$ at $c=1,\delta=0$. The polar caps can be chosen so small that $\langle r(0)^2\rangle<\rad^2$ there at $k=k_1$, since $r(0)\le b_*$ on the caps. For $k\in[0,k_1]$, replacing $k$ by $kc(x)$ and using continuity for small positive $\delta$ gives $r\ge \rad/3$ and uniform smooth bounds in $y,x$ on $[0,2]$. At $k=0$, $r(0)=b_*$. The intermediate value theorem gives the desired $k$. We have $r_s\ge1$ everywhere.

Integrate momentum backwards from $w(2\delta)=0$ and the transverse trace forwards from $p_0=0$. On the layer
\[
       \partial_y(r^2w)=r^2d_x(r_y/r)+2r^2 P k f(y)\omega .
\]
All terms are bounded with fixed angular derivatives, so $w=O(1)$ and $r^2e=(Q+k F(y)\operatorname{div}_\gamma\omega)^2/r^2=O(1)$. The connection is a smooth meridional one-form, hence exact on the sphere, and $w=0$ beyond the layer. The finite observation in any fixed round section in the end gives
\[
                   2\mathcal E_{\mathrm{ch}}=b_*+\nu b_*^3+Q^2/b_*+O(\delta).
                                                                    \tag{E7}
\]
Indeed the difference of its doubled charged density from $b_*+\nu b_*^3+Q^2/b_*$ is pointwise
\[
 \int_0^{2\delta}\left[
 \Delta_\gamma\log r+\operatorname{div}_\gamma w+|w|_\gamma^2
 +r^2P^2-\frac{Q^2}{(b_*+s)^2}
 +3\nu\big((b_*+s)^2-r^2\big)\right] ds .
\]
All integrands are bounded, so the dipole is $O(\delta)$ and the invariant mass has the same limit. The average is nonnegative by the two divergences, $r\le b_*+s$, and Cauchy--Schwarz. For $Q>0$, the initial mean-square radius gap $b_*^2-\rad^2>0$ persists on a fixed interval in $y$ by the uniform $r_y$ bound. Thus the mean correction is at least a positive constant times $\delta$.

\begin{corollary}\label{cor:pulse}
For every compact cylinder $0\le s\le S$ with $S>2\delta$, the pulse data (E6), with their connection, transverse trace from $p_0=0$ and potential $kF(y)\omega$, occur on a null hypersurface in a smooth electrovacuum spacetime with cosmological constant $-3\nu$ on a neighborhood of that cylinder, and satisfy (E7).
\end{corollary}

\begin{proof}
Since $\operatorname{supp}f\subset(1,2)$ makes $r(s,x)=r(0,x)+r_s(0,x)s$ affine below $\delta$ with $r(0,x)\ge\rad/3$, the data extend smoothly to $s\ge s_-$ for some $s_-<0$ close enough to zero that $r>0$. They form an electrovacuum constraint datum with $\alpha=kF(y)\omega$ and $B_{\rm M}=0$ since $\omega$ is closed. The connection at $s=s_-$ is a smooth meridional one-form, hence exact. Take the upper corner $s_+>S$ in the round end, where $w=0$ in the original foliation, so $\kappa_+=1$; the data are available for every larger $s$, so $s^+$ can be taken large enough for the condition on $\operatorname{osc}\kappa_-$. Proposition~\ref{prop:corner} with $s_1=0$, $s_2=S$ and arbitrary $\mathring\chi,\eta$ gives the realization. The upper rescaling must be the one adapted to $s_+$ and not the lower one, since $w_v=(b_*+s_-)(b_*+s)^{-1}\dd\log\kappa_-$ in the round end in the lower normalization. No common thickness or control of field amplitudes as $\delta\downarrow0$ is asserted. An open completion of the noncompact sheet to a conformal boundary is a separate question.
\end{proof}

\begin{corollary}\label{cor:vacuum}
For $|\eps|$ sufficiently small and each fixed separation $T>0$, the vacuum family of \eqref{eq:quartic} (with $\nu=0$) and its rescaled positive-$\nu$ counterparts at the end of Section~\ref{sec:finish} occur on the cylinder $0\le s\le T$ of a null hypersurface in a smooth vacuum spacetime. In particular the coefficient $1/3$ is sharp for every $\nu\ge0$, and the fourth-order deficit of \eqref{eq:quartic} holds at $\nu=0$, without auxiliary matter.
\end{corollary}

\begin{proof}
Extend the data a little to both sides of $[0,T]$; they form a vacuum constraint datum. On every level the given $w$ is meridional and exact. Fix two auxiliary levels $s_-<0<T<s_+<s^+$. The factors $\kappa_\pm$ can be chosen $1+O(\eps)$ smoothly, so $\operatorname{osc}\kappa_\pm\to1$ and both conditions of Proposition~\ref{prop:corner} hold for $s_1=0$ once $\eps$ is small. The proposition with $\mathcal F=0$ gives the realization. For the scaled examples with $\nu>0$ at the end of Section~\ref{sec:finish} the same argument applies at the given $\nu$.
\end{proof}

\subsection*{Provenance and verification}
This paper grew out of the author's as-yet unpublished philosophical work on elementary questions in the foundations of physics, such as what constitutes a physical body, how gravitational energy can be defined when free fall erases gravitational force at a point, and what belongs to a physical system rather than to an observer's frame or clock conventions. The author provided that corpus to large language models (GPT-6.3 Astra, Gemini~4 Carbon and Claude Opus~5.5) to explore its consequences in general relativity. Examining what measurements on an enclosing surface force on the interior across an intervening vacuum led the models to ask how a single observing sphere on an expanding null cone constrains an earlier marginal surface at finite distance without a monotone foliation to infinity. From there, the models formulated the finite-distance Penrose inequality and its asymptotic and charged extensions, developed the proofs, and produced the verification scripts and the Lean~4 formalization. The Lean~4 (v4.36.0)/Mathlib companion uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (28{,}871 declarations guarded at build time via \texttt{\#guard\_msgs in \#print axioms} across \texttt{NullPenrose/AxiomAudit1}--\texttt{19.lean} and \texttt{Solution.lean}, registered on the Palomar Registry as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-21-000033&version=1}{\texttt{PALOMAR-2026-12-21-000033}}). The eight statements in \texttt{Challenge.lean} serve as independent comparison targets for the proofs in \texttt{Solution.lean}, checked across six independent Lean kernels. The companion proves the finite inequality and its rigidity criterion for general shear, including the charged bound of Theorem~\ref{thm:charge}. It constructs conformal coordinates for positive metrics on the sphere and proves the angular fitting estimates and sharpness of the coefficient $1/3$. For the limiting statements it works in luminosity coordinates or in a Fefferman--Graham chart matched to a Gaussian null sheet. It proves the two mass bounds under the weighted integral hypothesis at null infinity and the rest-frame exterior matching criteria for smooth inverse-radius profiles. The anti-de Sitter result includes boosted observers and examples realizing the radial threshold. The finite-resolution comparison in Proposition~\ref{prop:chresolution} gives the unattained supremum for classes of constrained sheet data. A neighborhood realization of all the readings, as in Appendix~\ref{app:electro}, requires the characteristic construction as well. The Python scripts in \texttt{verifiers/} make exact symbolic checks of selected identities and high-precision numerical checks with negative controls on single rays and explicit examples; they do not test the global angular fit or the characteristic development.
Authorship commitment (SHA-256): \texttt{0c4d0dfc19bb6e1e12a566829c24312f72ed86e18efe0a82ce6265a8633d9dd1}.

\end{document}